\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}

\usepackage{mathbbol}
\usepackage[hidelinks,pdftitle={Forcing and the Borel Conjectures}]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]
\newcommand{\CH}{\mathsf{CH}}
\newcommand{\BC}{\mathsf{BC}}
\newcommand{\dBC}{\mathsf{dBC}}
\newcommand{\SN}{\mathcal{SN}}
\newcommand{\SM}{\mathcal{SM}}
\newcommand{\NN}{\mathcal N}
\newcommand{\MM}{\mathcal M}
\newcommand{\EE}{\mathcal E}
\newcommand{\PP}{\mathbb P}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\LL}{\mathbb L}
\newcommand{\Ma}{\mathbb{Ma}}
\newcommand{\Mi}{\mathbb{Mi}}
\newcommand{\res}{\upharpoonright}
\newcommand{\ctbl}{[2^\omega]^{\leq\aleph_0}}
\DeclareMathOperator{\epd}{epd}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ot}{otp}
\DeclareMathOperator{\stem}{stem}
\DeclareMathOperator{\diam}{diam}

\usepackage{xpatch}
\newcounter{proofdepth}

\xpretocmd{\proof}{%
	\stepcounter{proofdepth}%
	\ifnum\value{proofdepth}=1
	\else
	\fi
}{}{}

\xapptocmd{\endproof}{%
	\addtocounter{proofdepth}{-1}%
}{}{}
\newcounter{claim}[theorem]

\newtheorem{innerclaim}{Claim}

\newenvironment{claim}{%
	\refstepcounter{claim}%
	\begin{innerclaim}
	}{%
	\end{innerclaim}
}

\title{Forcing and the Borel Conjectures}
\author{Tatsuya Goto\\[2pt]
	\small Institute of Discrete Mathematics and Geometry, TU Wien,\\
	\small Wiedner Hauptstra\ss{}e 8--10/104, 1040 Wien, Austria\\
	\small e-mail: \texttt{goto.tatsuya@icloud.com}}
\date{\today}

\begin{document}
\maketitle
\begin{abstract}
A forcing with effective Axiom~A and the Laver property for its
fusion orders destroys the strong measure zero property of every
uncountable ground-model set when it adds a dominating real.
Over \(\mathsf{CH}\) we construct a proper forcing with the ordinary Laver
property that adds a dominating real and forces a ground-model
uncountable strong measure zero set to remain strong measure zero.
These results address Wohofsky's Question~2.18. We prove the Borel
conjecture in the iterations of increasing Sacks amoeba forcing,
the Miller square, and Zapletal's club-shooting forcing. We also
construct an uncountable strongly meager set in the Laver model and
prove the consistency of
\((\mathcal E,\mathcal M)^*=[2^\omega]^{\leq\aleph_0}\).
\end{abstract}

\tableofcontents

\section{Preliminaries}

The iteration proof of Laver's theorem uses single-stage destruction
of strong measure zero for old uncountable sets and preservation of
that failure through the remaining iteration \cite[Section 2.6]{woh}.
We recall the forcing notions and preservation results needed to
test which iterands can replace Laver forcing, and fix notation for
the questions about strongly meager sets and sums with closed null sets.

On \(2^\omega\), addition is coordinatewise modulo \(2\) and
\(\mu\) is Haar probability measure. Put
\[
 [s]=\{x\in 2^\omega:s\subseteq x\},\qquad
 [\sigma]_\infty=\bigcap_m\bigcup_{n\ge m}[\sigma_n].
\]
Partitioning \(\omega\) into infinitely many infinite sets gives
the following characterization of \emph{strong measure zero}.
\begin{equation}\label{eq:sn}
 X\in\SN\quad\text{iff}\quad
 \forall d\in\omega^\omega\ \exists\sigma\
 \bigl(\forall n\ |\sigma_n|=d(n)\ \land\ X\subseteq[\sigma]_\infty\bigr).
\end{equation}
Let \(\NN,\MM,\EE\) be the ideals of null sets, meager sets, and
subsets of \(F_\sigma\) null sets, respectively. Let \(\SM\) be the class of \emph{strongly meager sets}.
\[
 \SM=\{X:\forall N\in\NN\ (X+N\ne 2^\omega)\},\qquad
 (\EE,\MM)^*=\{X:\forall E\in\EE\ (X+E\in\MM)\}.
\]
The \emph{Borel conjecture} \(\BC\) asserts \(\SN=\ctbl\) and
the \emph{dual Borel conjecture} \(\dBC\) asserts \(\SM=\ctbl\).

Write \(V\) for the ground model. We use the convention that smaller
conditions are stronger. Write \(P\res p=\{q\in P:q\leq p\}\) for the
forcing below \(p\) in \(P\).
Write \(\leq^*\) for \emph{eventual domination} and \(\subseteq^*\) for
\emph{almost inclusion}. Reinterpret Borel codes in extensions.

\subsection{Forcing notions}\label{sec:forcing-definitions}

For a tree \(T\subseteq A^{<\omega}\) put
\[
 [T]=\{x\in A^\omega:\forall n\ x\res n\in T\},\qquad
 \operatorname{succ}_T(s)=\{a\in A:s^\frown a\in T\}.
\]
A \emph{splitting node} \(s\) has \(|\operatorname{succ}_T(s)|>1\).
Write \(\operatorname{Split}(T)\) for these nodes and \(\stem(T)\)
for the \emph{stem}, the first splitting node when it exists. Write \(T_s\) for the nodes
of \(T\) comparable with \(s\), and \(T_S=\bigcup_{s\in S\cap T}T_s\).
A \emph{pure extension} of a Laver, Miller, or ultralaver tree
preserves the stem.

\begin{definition}\label{def:laver-miller}
\emph{Laver forcing} \(\LL\) consists of nonempty trees \(T\subseteq
\omega^{<\omega}\) with a stem, with \(|\operatorname{succ}_T(s)|=\aleph_0\)
for all \(s\in T\) extending the stem. \emph{Miller forcing} \(\Mi\)
consists of nonempty trees \(T\subseteq\omega^{<\omega}\) such that
\[
 |\operatorname{succ}_T(s)|\in\{1,\aleph_0\}\quad(s\in T),\qquad
 \forall s\in T\ \exists t\in\operatorname{Split}(T)\quad s\subseteq t .
\]
Both orders are inclusion. The \emph{Miller square} \(\Mi\times\Mi\)
has the coordinatewise order. An \emph{increasing Laver real} uses
the isomorphic presentation on strictly increasing sequences,
via \(s\mapsto(\sum_{j\leq i}(s(j)+1)-1)_{i<|s|}\). See \cite[Section 2.3]{woh}\cite[Section 1]{spinas}.
\end{definition}

\begin{definition}\label{def:mathias}
\emph{Mathias forcing} \(\Ma\) consists of
\[
 [a,A]=\{a\cup v:v\in[A]^\omega\},\qquad
 a\in[\omega]^{<\omega},\quad A\in[\omega]^\omega,\quad a<A,
\]
ordered by inclusion. Here \(a<A\) means that every element of
\(a\) precedes every element of \(A\). See \cite[Chapter 24]{halb}.
\end{definition}

\begin{definition}\label{def:sacks-amoeba}
A \emph{Sacks tree} is a nonempty \(T\subseteq2^{<\omega}\) with a splitting
extension of each node. Enumerate \(\operatorname{Split}(T)\) as
\((s_T(i))_i\), first by the number of proper splitting predecessors,
then lexicographically. A Sacks tree is \emph{increasing} when
\((|s_T(i)|)_i\) is strictly increasing. \emph{Increasing Sacks amoeba forcing} \(\mathbb A\) consists of \((T,k)\) with \(T\) increasing Sacks tree
and \(k\in\omega\). Its order and fusion orders are
\[
 \begin{aligned}
 (U,j)\leq(T,k)&\quad\text{iff}\quad
 U\subseteq T,\quad k\leq j,\quad
                       s_U\res(k+1)=s_T\res(k+1),\\
 (U,j)\leq^m(T,k)&\quad\text{iff}\quad
 U\subseteq T,\quad j=k,\quad
                       s_U\res(k+m+1)=s_T\res(k+m+1).
 \end{aligned}
\]
See \cite[Definitions 2.1 and 3.1]{sw}.
\end{definition}

\begin{definition}\label{def:zapletal}
Let \(\Omega\) be the club of countable \(\alpha>\omega\) closed
under ordinal exponentiation. Put
\[
 \begin{aligned}
 \mathcal F_\alpha&=\{f:\alpha\to\alpha:
    f\text{ is continuous and strictly increasing}\},\\
 H_a^\alpha&=\{f\in\mathcal F_\alpha:|\ran(f)\cap a|=\aleph_0\}.
 \end{aligned}
\]
The sets \(H_a^\alpha\) for \(a\subseteq\alpha\) of order type
\(\omega\) generate the \(\sigma\)-ideal \(J_\alpha\).
Zapletal's \emph{club-shooting forcing} \(P_S\) consists of Borel
\(J_\alpha\)-positive \(B\subseteq\mathcal F_\alpha\), with
\(\alpha=\alpha(B)\in\Omega\). Its order is
\[
 B'\leq B\quad\text{iff}\quad
 \alpha(B')\geq\alpha(B)\ \land\ \forall f\in B'\
                           f\res\alpha(B)\in B.
\]
See \cite[Section 4.2]{zapletal}.
\end{definition}

\begin{definition}\label{def:ultralaver}
Let \(H\) be countably infinite and
\(\bar D=(D_s)_{s\in H^{<\omega}}\) a system of free ultrafilters
on \(H\). \emph{Ultralaver forcing} \(\mathbb L_{\bar D}\) consists of
nonempty trees \(T\subseteq H^{<\omega}\) with a stem and
\[
 \operatorname{succ}_T(s)\in D_s
              \quad(s\in T,\ \stem(T)\subseteq s).
\]
The order is inclusion. Same-stem intersections give
\(\sigma\)-centeredness \cite[Definition 1.1 and Lemma 1.2]{gksw}.
\end{definition}

\subsection{Iteration and preservation}

A \emph{slalom} is a sequence of finite sets \(S_n\). It has \emph{width} \(w\)
when \(|S_n|\leq w(n)\) for every \(n\).
The \emph{Laver property} requires, for a sequence \((B_n)_{n\in\omega}\in V\) of finite sets and
\(p\Vdash\dot u\in\prod_n B_n\),
\[
 \exists q\leq p\ \exists (S_n)_n\in V\quad
 S_n\subseteq B_n,\qquad |S_n|\leq 2^n,\qquad
 q\Vdash\forall n\ \dot u(n)\in S_n .
\]
Equivalently one can use any positive width tending to infinity.
For widths \(w,v\), decide a finite prefix, then use finite blocks
\(I_n\) with \(w(n)\leq\min_{i\in I_n}v(i)\) and project the slalom.

All iterations have countable support, with iterands computed in
the current model. Given a generic filter \(G\) for an iteration, write
\(G_\alpha\) for the induced generic filter for the initial segment of
length \(\alpha\) and \(V_\alpha=V[G_\alpha]\) for the corresponding model.
We use preservation of the Laver property for proper iterands
\cite[Proposition 2.14]{woh}. Under \(\CH\),
the iteration of \(\omega_2\) proper iterands of size at most
\(\aleph_1\) preserves \(\CH\) at intermediate stages and is
\(\aleph_2\)-cc \cite[Section 20]{halb}\cite[Section 2.6]{woh}.
For \(X\in[2^\omega]^{\aleph_1}\) in the final model, the
antichains deciding an enumeration of \(X\) use only boundedly
many coordinates, so \(X\) occurs at an earlier stage.

For a forcing \(P\) with the Laver property and a ground-model
\(X\subseteq 2^\omega\) with \(X\notin\SN\), we have
\(P\Vdash\check X\notin\SN\) \cite[Lemma 2.20, p.~164]{woh}.

For an increasing Laver real \(\ell\) and uncountable \(X\in V\),
Laver's destruction lemma gives
\begin{equation}\label{eq:laver-cover}
 V[\ell]\models
 \neg\exists\sigma\
 \bigl(\forall n\ |\sigma_n|=\ell(n)\ \land\ X\subseteq[\sigma]_\infty\bigr)
 \qquad\text{\cite[Lemma 2.15]{woh}.}
\end{equation}

\section{Effective Axiom A and strong measure zero}

Wohofsky asked whether a forcing with the Laver property can add a
dominating real while preserving an uncountable strong measure zero
set \cite[Question 2.18]{woh}. We rule out such a forcing when it
satisfies effective Axiom~A and has the Laver property for the same
fusion orders. The criterion gives \(\BC\) for the increasing Sacks
amoeba and Miller square iterations, answering the question about
the amoeba model \cite[Question 2.41]{woh}.

\begin{definition}\label{def:effective}
Fix a real parameter \(z\) and a recursive \emph{strongly normal} theory
\(T\), so \(H(\theta)\models T\) for all sufficiently large regular
\(\theta\). A \emph{candidate} is a countable transitive model \(M\)
of \(T\) containing \(z\). \emph{Effective Axiom~A}
\cite[Definition 2.8]{kellner} requires
\[
 P,\leq\ \in\Sigma^1_1(z),\qquad
 \{(n,q,p)\in\omega\times P\times P:q\leq_n p\},\ \epd\ \in\Sigma^1_2(z).
\]
In \(V\) and each candidate, \(\leq\) is a partial order and
\(\epd((b_i)_i,q)\) certifies that \(\{b_i:i\in\omega\}\)
is predense below \(q\). In \(V\) the fusion condition is
\[
 \forall (p_n)_n\text{ with }p_{n+1}\leq_n p_n\ (n\in\omega)
 \quad\exists q\in P\ \forall n\ q\leq p_n .
\]
In each candidate, for every dense \(D\), \(p\in P\), and \(n\in\omega\),
\[
 \exists q\leq_n p\ \exists (b_i)_i\in D^\omega\quad
                       \epd((b_i)_i,q).
\]
\end{definition}

The \emph{Laver property for the fusion relations}
\cite[Definition 5.3]{bjs} requires \(K\in(\omega\setminus\{0\})^\omega\)
such that, given \(p\Vdash\dot a\in E\) for a finite set \(E\)
and \(n\in\omega\), there are
\begin{equation}\label{eq:fl}
 q\leq_n p,\qquad F\subseteq E,\qquad |F|\leq K(n),\qquad
 q\Vdash\dot a\in F.
\end{equation}
Fusion and blocking give the ordinary Laver property from
\eqref{eq:fl}.

\begin{theorem}\label{thm:effective}
Suppose \(P\) satisfies effective Axiom~A and \eqref{eq:fl} for
the witnessing fusion relations. If \(P\) adds a dominating real,
then \(P\Vdash\check X\notin\SN\) for every uncountable
\(X\subseteq 2^\omega\) in \(V\).
\end{theorem}

\begin{proof}
Fix witnesses \(z,T,(\leq_n)_n,\epd\) to effective Axiom~A, with \(K\)
witnessing \eqref{eq:fl} for these fusion relations. Let \(\dot G\) be the
canonical name for the \(P\)-generic filter.
By \cite[Lemma 2.9 and Section 2.4]{kellner}, effective Axiom~A makes
\(P\) transitive nep and hence proper. In particular, for every candidate
\(M\), writing \(P^M\) for the interpretation of \(P\) in \(M\), every
\(r\in P^M\) has an \(M\)-generic extension \(q\leq r\) forcing that
\(\dot G\cap P^M\) is \(P^M\)-generic over \(M\).

Suppose \(p_0\Vdash\check X\in\SN\). Choose names \(\dot d,\dot\sigma\)
with \(\dot d\) dominating and
\(p_0\Vdash\forall n\ |\dot\sigma_n|=\dot d(n)\ \land\
\check X\subseteq[\dot\sigma]_\infty\).
Fix a sufficiently large regular cardinal \(\theta\) and a countable
\(N\prec H(\theta)\) containing \(P,p_0,\dot\sigma\). In \(N\), choose a
sequence of maximal antichains of \(P\res p_0\) deciding the respective
\(\dot\sigma_n\). Take an \(N\)-generic \(p\leq p_0\) and enumerate the
intersections of these antichains with \(N\):
\[
 A_n=\{a_{n,i}:i\in\omega\},\qquad
 a_{n,i}\Vdash\dot\sigma_n=u_{n,i},\qquad
 A_n\text{ predense below }p .
\]
Let \(t\) be a real coding the array \((a_{n,i},u_{n,i})_{n,i\in\omega}\).
Use these countable names and \(\dot d(n)=|\dot\sigma_n|\) below \(p\).
For any forcing extension \(W\) of \(V\), let \(P^W\) be the
interpretation of \(P\) in \(W\) using \(z\). Predensity and the antichain
property transfer to \(W\) by Shoenfield absoluteness. So does
\(p\Vdash x\in[\dot\sigma]_\infty\), for each \(x\in X\), since it says
\begin{equation}\label{eq:each-x}
 \forall r\in P\res p\ \forall m\ \exists n\ge m\ \exists i\
                  (r\parallel a_{n,i}\ \land\ u_{n,i}\subseteq x).
\end{equation}
Here \(r\parallel a\) denotes compatibility.

\begin{claim}
For every candidate \(M\) containing \(z,p,t\),
\begin{equation}\label{eq:internal-dom}
 M\models \forall f\in\omega^\omega\
                    (p\Vdash_{P^M}\check f\leq^*\dot d).
\end{equation}
\end{claim}

\begin{proof}
Fix such a candidate \(M\). By analytic absoluteness,
\(M\) also sees the \(A_n\) as predense below \(p\).
If \eqref{eq:internal-dom} fails, choose \(f\in M\cap\omega^\omega\)
and \(r\in P^M\res p\) forcing
\(f\not\leq^*\dot d\) in \(M\). Take an \(M\)-generic \(q\leq r\) and a
\(V\)-generic filter \(G\subseteq P\) containing \(q\). With \(H=G\cap P^M\),
\[
 A_n\cap H=A_n\cap G\text{, so } \dot d[H]=\dot d[G].
\]
The arithmetic failure of domination in \(M[H]\) would then hold
in \(V[G]\), a contradiction.
\end{proof}

\begin{claim}\label{cl:dom-extension}
In every forcing extension \(W\) of \(V\),
\(p\Vdash_{P^W}\check f\leq^*\dot d\) for each \(f\in W\cap\omega^\omega\).
\end{claim}

\begin{proof}
The assertion \eqref{eq:internal-dom} for all candidates containing
\(z,p,t\) is \(\Pi^1_2\) because a counterexample codes a well-founded
countable model and its satisfaction relation. By Shoenfield absoluteness,
it holds in \(W\). The joint assertion of the claim is
\[
 \forall f\ \forall r\in P^W\res p\ \exists s\leq r\ \exists m\
 \forall n\geq m\
 \forall i\in\{j:|u_{n,j}|<f(n)\}\quad s\perp a_{n,i}.
\]
If the assertion fails in \(W\), it fails in \(H(\chi)^W\) for a
sufficiently large regular cardinal \(\chi\) in \(W\). This failure
reflects to the collapse of a countable elementary submodel containing
\(z,p,t\), contradicting \eqref{eq:internal-dom} in \(W\).
\end{proof}

In \(V\) put \(p_\varnothing=p\). At each \(s\in\omega^{<\omega}\) of length \(n\)
apply \eqref{eq:fl} for every \(j\in\omega\), obtaining
\[
 \begin{gathered}
 p_{s^\frown j}\leq_n p_s,\qquad
 F_{s^\frown j}\subseteq2^j,\qquad |F_{s^\frown j}|\leq K(n),\\
 p_{s^\frown j}\Vdash(\dot\sigma_n{}^\frown0^\omega)\res j
                    \in F_{s^\frown j}.
 \end{gathered}
\]
If the first \(j\) bits of \(u_{n,i}{}^\frown0^\omega\) lie outside
\(F_{s^\frown j}\), then a common extension of \(a_{n,i}\) and
\(p_{s^\frown j}\) would force that the same prefix of
\(\dot\sigma_n{}^\frown0^\omega\) lies both inside and outside
\(F_{s^\frown j}\). Thus
\begin{equation}\label{eq:prefix-incompatibility}
 \forall i\in\omega\quad
 \bigl((u_{n,i}{}^\frown0^\omega)\res j\notin F_{s^\frown j}
        \ \Longrightarrow\ p_{s^\frown j}\perp a_{n,i}\bigr).
\end{equation}
For fixed \(s,j\), this is \(\Pi^1_1\), since the existence of a common
extension in \(P\) is \(\Sigma^1_1\). Fusion yields the \(\Pi^1_2\) assertion
\[
 \forall h\in\omega^\omega\ \exists r\in P\ \forall n\
           r\leq p_{h\res n}.
\]
By Shoenfield absoluteness, \eqref{eq:prefix-incompatibility} and the fusion
assertion hold in every forcing extension of \(V\).

Fix an increasing Laver real \(\ell\) over \(V\).
For \(f\in\omega^\omega\cap V[\ell]\), take an interval partition
\(\omega=\bigsqcup_n I_n\) with \(|I_n|=K(n)\) and put
\[
 h(n)=\max_{i\in I_n}f(i).
\]
By the fusion assertion in \(V[\ell]\), choose
\(r\in P^{V[\ell]}\) with \(r\leq p_{h\res n}\) for all \(n\).

Since $h \in V[\ell]$ and $r \le p$, we have
\begin{equation}\label{eq:branch-dom}
	r\Vdash_{P^{V[\ell]}}\check h\leq^*\dot d.
\end{equation}

\begin{claim}\label{cl:branch-cover}
\[
 r\Vdash_{P^{V[\ell]}}\ \check X\subseteq
             \limsup_n\bigcup_{s\in F_{h\res(n+1)}}[s].
\]
The inclusion also holds in \(V[\ell]\).
\end{claim}

\begin{proof}
For each \(n\), put \(s=h\res n\) and \(j=h(n)\). The node
\(s^\frown j=h\res(n+1)\) is a finite sequence of natural numbers, so
its condition \(p_{s^\frown j}\) and its set of words \(F_{s^\frown j}\)
were chosen in \(V\). By \eqref{eq:prefix-incompatibility} and
\(r\leq p_{s^\frown j}\), \(r\) is incompatible with \(a_{n,i}\) in
\(P^{V[\ell]}\) whenever
\((u_{n,i}{}^\frown0^\omega)\res j\notin F_{s^\frown j}\).
The antichain \(A_n\) is predense below \(p\) in \(P^{V[\ell]}\), so any
generic filter containing \(r\leq p\) meets \(A_n\). Its member
\(a_{n,i}\) gives \(\dot\sigma_n\) the value \(u_{n,i}\), whose first
\(j\) bits after padding with zeros must therefore lie in
\(F_{s^\frown j}\). This gives
\[
 r\Vdash_{P^{V[\ell]}}(\dot\sigma_n{}^\frown0^\omega)\res h(n)
                 \in F_{h\res(n+1)}.
\]
Let \(G\subseteq P^{V[\ell]}\) be generic over \(V[\ell]\) with \(r\in G\),
and write \(\sigma=\dot\sigma[G]\) and \(d=\dot d[G]\). For each \(x\in X\),
\eqref{eq:each-x} gives infinitely many \(n\) with \(\sigma_n\subseteq x\).
By (\ref{eq:branch-dom}), \(h(n)\leq d(n)=|\sigma_n|\) for all
sufficiently large \(n\). For every \(n\) satisfying both properties,
\[
 x\res h(n)=\sigma_n\res h(n)
   =(\sigma_n{}^\frown0^\omega)\res h(n)\in F_{h\res(n+1)}.
\]
Thus \(x\) belongs to the union of cylinders for infinitely many \(n\),
which proves the forced inclusion.

It also holds in $V[\ell]$ using Borel absoluteness.
\end{proof}

\begin{claim}
\(V[\ell]\models X\in\SN\).
\end{claim}

\begin{proof}
Work in \(V[\ell]\). Since \(|F_{h\res(n+1)}|\leq K(n)=|I_n|\), choose an
injection \(e_n:F_{h\res(n+1)}\to I_n\) for each \(n\). For each
\(s\in F_{h\res(n+1)}\), put \(\tau_i=s\res f(i)\) at position
\(i=e_n(s)\). The inequality \(f(i)\leq h(n)=|s|\) ensures that
\(|\tau_i|=f(i)\). Put \(\tau_i=0^{f(i)}\) at every unassigned position.

By Claim~\ref{cl:branch-cover}, each \(x\in X\) extends a word
\(s\in F_{h\res(n+1)}\) for infinitely many \(n\). For each such \(n\),
\(x\) extends \(\tau_{e_n(s)}\). These positions lie in disjoint blocks
\(I_n\), so \(x\in[\tau]_\infty\). Since \(f\in\omega^\omega\cap V[\ell]\)
was arbitrary, \eqref{eq:sn} gives \(X\in\SN\) in \(V[\ell]\).
\end{proof}

Taking the length function to be \(\ell\) in \eqref{eq:sn} now
contradicts \eqref{eq:laver-cover}.
\end{proof}

\subsection{Increasing Sacks amoeba and the Miller square}

\begin{lemma}[{\cite[Lemma 3.2]{sw}}]\label{lem:amoeba-antichains}
Let \(p\in\mathbb A\) and \(m\in\omega\). For every sequence
\((A_h)_{h\in\omega}\) of maximal antichains in \(\mathbb A\), there are
\(q\leq^m p\) and countable sets \(B_h\subseteq A_h\) such that each
\(B_h\) is predense below \(q\).
\end{lemma}

\begin{lemma}[{\cite[BlackBox 3.5]{sw}}]\label{lem:amoeba-purely-open}
Let \(p\in\mathbb A\) and let \(\mathcal U\subseteq\mathbb A\) be
purely open below \(p\), meaning that whenever \(v\leq p\) belongs to
\(\mathcal U\), every \(u\leq^0 v\) belongs to \(\mathcal U\).
Then there exists \(p'\leq^0 p\) such that for every \(v\leq p'\),
\[
 (\exists u\in\mathcal U\ \ u\leq^0 v)\ \Longrightarrow\ v\in\mathcal U.
\]
\end{lemma}

\begin{lemma}[{\cite[Corollary 2.3 and the following remark]{spinas}}]\label{lem:miller-rectangle-cover}
Let \(D\subseteq\Mi\times\Mi\) be open dense and
\((P,Q)\in\Mi\times\Mi\). There is an extension \((P',Q')\leq(P,Q)\),
pure in each coordinate, and a sequence \(((U_i,V_i))_i\in D^\omega\)
such that
\[
 [P']\times[Q']\subseteq\bigcup_{i\in\omega}[U_i]\times[V_i].
\]
Moreover, \((P',Q')\) can be chosen so that for every
\((x,y)\in[P']\times[Q']\) there are \(n,m\in\omega\) with
\((P'_{x\res n},Q'_{y\res m})\in D\).
\end{lemma}

\begin{lemma}[{\cite[Main Lemma 4.2]{spinas}}]\label{lem:miller-pure-decision}
Let \(\varphi=\bigvee_{i<k}\varphi_i\) be a finite disjunction in the
forcing language of \(\Mi\times\Mi\), and let \((P,Q)\in\Mi\times\Mi\)
force \(\varphi\).
There is an extension \((P',Q')\leq(P,Q)\), pure in each coordinate,
and indices \(i_0,i_1<k\) with the following property. Put
\(s=\stem(P')\) and \(t=\stem(Q')\). For every
\(a\in\operatorname{succ}_{P'}(s)\) and
\(b\in\operatorname{succ}_{Q'}(t)\),
\[
 \begin{aligned}
 a<b&\quad\Longrightarrow\quad
 (P'_{s^\frown a},Q'_{t^\frown b})\Vdash\varphi_{i_0},\\
 a>b&\quad\Longrightarrow\quad
 (P'_{s^\frown a},Q'_{t^\frown b})\Vdash\varphi_{i_1}.
 \end{aligned}
\]
\end{lemma}

\begin{corollary}\label{cor:products}
Over \(\CH\), the \(\omega_2\)-stage iterations of \(\mathbb A\)
and \(\Mi\times\Mi\) each force \(\BC\).
\end{corollary}

\begin{proof}
We verify the hypotheses of Theorem~\ref{thm:effective} for both forcings
and then apply it at a stage of the iteration.

For \(\mathbb A\), use the fusion relations of
Definition~\ref{def:sacks-amoeba}. Code trees by their characteristic
functions on \(2^{<\omega}\). Being a Sacks tree is arithmetical, since
the tree axioms and the existence of a splitting extension of each node
involve only quantifiers over finite sequences. Splitting status, the
number of splitting predecessors, and lexicographic order are arithmetical,
so the graph of \(s_T\) and the increasing property are arithmetical in \(T\).
Thus \(\mathbb A\), its forcing order, and the relation
\(\{(m,q,p):q\leq^m p\}\) are arithmetical, hence \(\Delta^1_1\).
The two order relations are expressed by tree inclusion and agreement of
finitely many splitting nodes. The intersection of the trees in a fusion
sequence is a lower bound, since arbitrarily long initial segments of the
splitting enumeration are preserved.

For \(q=(Q,k)\in\mathbb A\) and \((b_i)_i\in\mathbb A^\omega\), define
\(\epd((b_i)_i,q)\) to hold iff for every \(r=(R,d)\leq q\),
there exist \(\ell,j,i\in\omega\) and \(S\subseteq 2^\ell\) such that
\((R_S,j),(Q_S,j)\in\mathbb A\) and
\[
 (R_S,j)\leq r,\qquad (R_S,j)\leq(Q_S,j),\qquad (Q_S,j)\leq b_i.
\]
Here \(S\) is a finite set of binary sequences of length \(\ell\).
Membership in \(T_S\) is arithmetical uniformly in \(T\) and a finite code
for \(S\). In the definition of \(\epd\), the condition and order predicates
are arithmetical, and \(\ell,j,i,S\) can all be coded by natural numbers.
Since the only real quantifier is the universal quantifier over \(R\),
we have \(\epd\in\Pi^1_1\).
Then \(\{b_i:i\in\omega\}\) is predense below \(q\), since for each
\(r\leq q\), the condition \((R_S,j)\) is a common extension of \(r\)
and some \(b_i\).

\begin{claim}
For every dense \(D\subseteq\mathbb A\), \(p\in\mathbb A\), and
\(m\in\omega\), there exist \(q\leq^m p\) and \((b_i)_i\in D^\omega\)
such that \(\epd((b_i)_i,q)\).
\end{claim}

\begin{proof}
Fix a dense set \(D\subseteq\mathbb A\), \(p=(T,k)\), and \(m\in\omega\).
Choose a maximal antichain \(A\subseteq D\). Applying
Lemma~\ref{lem:amoeba-antichains} to the constant sequence \((A)_h\),
obtain \(p_0\leq^m p\) and a countable set \(B=\{b_i:i\in\omega\}\subseteq A\)
predense below \(p_0\). Put
\[
 \mathcal U=\{v\in\mathbb A:\exists i\in\omega\ v\leq b_i\}.
\]
This set is open, hence purely open below \(p_0\).
By Lemma~\ref{lem:amoeba-purely-open}, starting its fusion at splitting
index \(k+m\),
there is \(q=(Q,k)\leq^m p_0\)
such that for every \(v=(V,j)\leq q\) with
\(|s_V(j)|\geq |s_Q(k+m)|\),
\[
 (\exists u\in\mathcal U\ \ u\leq^0 v)\ \Longrightarrow\ v\in\mathcal U.
\]
Starting the fusion at \(k+m\) preserves the first \(k+m+1\) splitting
nodes and processes all finite approximations ending at or above that level,
which gives this restricted form of Lemma~\ref{lem:amoeba-purely-open}.

Given \(r=(R,d)\leq q\), predensity of \(B\) below \(p_0\) yields a
common extension \(r'=(R',j)\leq r,b_i\) for some \(i\). Increase \(j\)
so that \(j>d\) and \(\ell=|s_{R'}(j)|\geq |s_Q(k+m)|\), and put
\(S=R'\cap 2^\ell\). By the finite approximation observation following
\cite[Definition 3.1]{sw}, both \((R_S,j)\) and \((Q_S,j)\) belong to
\(\mathbb A\) and have the same first \(j+1\) splitting nodes as \(R'\). Thus
\[
 (R_S,j)\leq r,\qquad (R_S,j)\leq(Q_S,j),\qquad (Q_S,j)\leq q.
\]
Since \(r'\leq^0(Q_S,j)\) and \(r'\in\mathcal U\), the restricted form of
Lemma~\ref{lem:amoeba-purely-open} gives
\((Q_S,j)\in\mathcal U\). Hence \((Q_S,j)\leq b_{i'}\) for some \(i'\),
which proves \(\epd((b_i)_i,q)\) as required.
\end{proof}

Finite localization has bound \(K(m)=3^m\)
\cite[BlackBox 3.13]{sw}.

For \(\Mi\times\Mi\), the condition set and forcing order are arithmetical
by Definition~\ref{def:laver-miller}, since the Miller tree axioms and
tree inclusion quantify only over finite sequences and natural numbers.
Fix a recursive injective node code increasing on
proper extension. Let \(B_n(T)\) be the first \(n+1\) splitting nodes in code
order, and \(S_n(T,s)\) the first \(n+1\) elements of
\(\operatorname{succ}_T(s)\). Put
\[
 \begin{aligned}
 A_n(T)&=B_n(T)\cup
 \{\nu_T(s,a):s\in B_n(T),\ a\in S_n(T,s)\},\\
 T'\leq_n T&\quad\text{iff}\quad
 T'\subseteq T\ \land\ A_n(T)\subseteq\operatorname{Split}(T').
 \end{aligned}
\]
Here \(\nu_T(s,a)\) is the first splitting extension of \(s^\frown a\).
The relation \(\{(n,T',T):T'\leq_n T\}\) is arithmetical, since
\(B_n(T)\), \(S_n(T,s)\), and \(A_n(T)\) are defined arithmetically in \(T\).
Use the coordinatewise fusion orders on \(\Mi\times\Mi\).
Along \(T_{n+1}\leq_n T_n\), the sets \(A_n(T_n)\) increase.
Each retained node eventually enters \(B_n(T_n)\), by finiteness
of the smaller codes, and gains infinitely many protected successor
directions. The initial-segment closure of \(\bigcup_n A_n(T_n)\)
is a Miller lower bound.

Since the node code increases on extension and \(\nu_T(s,a)\) is the
first splitting extension of \(s^\frown a\), the set \(A_n(T)\) contains
all splitting predecessors of its members.
For each \(s\in A_n(T)\), form the tree
\[
 U_s=\bigcup\{T_{s^\frown a}:a\in\operatorname{succ}_T(s),\
                            \nu_T(s,a)\notin A_n(T)\}.
\]
This is a Miller tree with stem \(s\), since only finitely many successor
directions are omitted. Each branch of \(T\) belongs to the piece indexed
by its last splitting node in \(A_n(T)\), so
\[
 [T]=\bigsqcup_{s\in A_n(T)}[U_s],\qquad
 |A_n(T)|\leq(n+1)(n+2).
\]
If \(U'_s\) is a pure extension of \(U_s\) for each \(s\in A_n(T)\), then
\(T'=\bigcup_{s\in A_n(T)}U'_s\) is a Miller tree. Every node of \(T'\)
has a splitting extension in one of the pieces. Each node of \(A_n(T)\)
remains splitting in its own piece, and any splitting node outside
\(A_n(T)\) lies in a single piece above its stem, since all splitting
predecessors of the protected nodes belong to \(A_n(T)\). Hence
\(T'\leq_n T\) and \([T']=\bigcup_s[U'_s]\).

Define the certificate of predensity by
\[
 \epd(((U_i,V_i))_i,(Q,R))\quad\text{iff}\quad
 [Q]\times[R]\subseteq\bigcup_i[U_i]\times[V_i].
\]
This is \(\Pi^1_1\), since branch membership is arithmetical and the
inclusion quantifies universally over pairs of reals.
Assume \(\epd(((U_i,V_i))_i,(Q,R))\) and fix \((Q',R')\leq(Q,R)\).
Then the nonempty Polish space \([Q']\times[R']\) is the union of the
countably many relatively closed sets
\[
 ([Q']\cap[U_i])\times([R']\cap[V_i])\qquad(i\in\omega).
\]
By the Baire category theorem, one of these sets has nonempty relative
interior. Thus for some \(s\in Q'\), \(t\in R'\), and \(i\in\omega\),
\[
 [Q'_s]\times[R'_t]\subseteq[U_i]\times[V_i].
\]
Both restrictions are Miller trees, and since the trees are pruned,
the inclusion of their branch sets gives \(Q'_s\subseteq U_i\) and
\(R'_t\subseteq V_i\). Hence \((Q'_s,R'_t)\) is a common extension of
\((Q',R')\) and \((U_i,V_i)\), proving predensity below \((Q,R)\).

\begin{claim}
For every dense \(D\subseteq\Mi\times\Mi\), \(p\in\Mi\times\Mi\), and
\(n\in\omega\), there are \(q\leq_n p\) and \((b_i)_i\in D^\omega\)
such that \(\epd((b_i)_i,q)\).
\end{claim}

\begin{proof}
First suppose that \(D\) is open dense, and write \(p=(T,W)\).
Decompose \(T\) and \(W\) into the pieces \(U_s\) for \(s\in A_n(T)\)
and \(V_t\) for \(t\in A_n(W)\), respectively, as above.
Process the finitely many pairs \((s,t)\in A_n(T)\times A_n(W)\)
successively. For each pair, apply Lemma~\ref{lem:miller-rectangle-cover}
to the current two pieces, replace them by the resulting pure extensions,
and record the countably many conditions from \(D\) whose rectangles cover
their product of branch sets. Any subsequent refinement of either piece
preserves this covering property.
Let \(U'_s\) and \(V'_t\) be the final pieces and put
\[
 Q=\bigcup_{s\in A_n(T)}U'_s,\qquad
 R=\bigcup_{t\in A_n(W)}V'_t,\qquad q=(Q,R).
\]
By the reassembly observation, \(q\leq_n p\). Enumerate all the recorded
conditions as \(b_i=(P_i,W_i)\) for \(i\in\omega\). Then
\[
 [Q]\times[R]
 =\bigcup_{(s,t)\in A_n(T)\times A_n(W)}[U'_s]\times[V'_t]
 \subseteq\bigcup_{i\in\omega}[P_i]\times[W_i].
\]
Thus \((b_i)_i\in D^\omega\) and \(\epd((b_i)_i,q)\).
For a general dense \(D\), apply this argument to its downward closure and
weaken each recorded condition to a member of \(D\). The covering
property is preserved.
\end{proof}

For a finite name \(\dot a\) with \(p=(T,W)\Vdash\dot a\in E\), refine
the pairs of pieces successively in the same manner. For each pair, thin
the successor sets of their stems to disjoint infinite sets and apply
Lemma~\ref{lem:miller-pure-decision} to the disjunction
\(\bigvee_{e\in E}(\dot a=\check e)\). The restrictions to pairs of immediate
successors are predense below the resulting condition, so the lemma bounds
the name by two values on each refined rectangle. Reassembling yields a
condition \(q\leq_n p\), below which the final pairs of pieces are predense
by the covering criterion. Consequently \eqref{eq:fl} holds with
\(K(n)=2(n+1)^2(n+2)^2\).

For both forcings, the constructions work in each candidate,
taking its theory to include the existence of
\(\mathcal P(\omega)\) so that maximal antichains can be chosen internally.
Thus both forcings satisfy effective Axiom~A and \eqref{eq:fl}.

Both forcings add dominating reals
\cite[Section 1 and Lemma 3.22]{sw} and have size at most
\(\aleph_1\) under \(\CH\). For uncountable \(X\) in the final model, choose
\(\alpha<\omega_2\) and \(Y\in V_\alpha\) with \(Y\subseteq X\) and
\(|Y|=\aleph_1\).
Theorem~\ref{thm:effective} gives \(V_{\alpha+1}\models Y\notin\SN\).
The tail has the Laver property and preserves this failure
\cite[Lemma 2.20]{woh}. Hence \(X\notin\SN\).
\end{proof}

\section{A proper forcing with the ordinary Laver property}

Theorem~\ref{thm:effective} raises the question whether a proper
forcing with the ordinary Laver property and a dominating real must
destroy all old uncountable strong measure zero sets. Over \(\CH\),
we answer the existence part of Wohofsky's Question~2.18 affirmatively
\cite{woh}. Mathias forcing adds the dominating real, and a second
stage supplies covers of a fixed old uncountable strong measure zero
set. The composite forcing is proper and has the Laver property.

\begin{theorem}\label{thm:counter}
Assume \(\CH\). There exist \(X\subseteq 2^\omega\) of size \(\aleph_1\)
and a proper forcing \(\PP\) with the Laver property such that
\[
 X\in\SN,\qquad
 \PP\text{ adds a dominating real},\qquad \PP\Vdash\check X\in\SN.
\]
\end{theorem}

Mathias forcing \(\Ma\) from Definition~\ref{def:mathias} is proper
and has the Laver property \cite[Section 2.6]{woh}\cite[Chapter 24]{halb}.
Let \(G\subseteq\Ma\) be \(V\)-generic with Mathias real \(m\).
Thinning the infinite part \(A\) of a condition \([a,A]\) shows that
the increasing enumeration of \(m\) dominates over \(V\).

\begin{theorem}[Parametrized Galvin--Prikry {\cite[Theorem 2.1]{miller-comb}}]\label{thm:galvin-prikry}
Let \(A\in[\omega]^\omega\), let \(K\subseteq 2^\omega\) be nonempty
perfect or a singleton, and let \(c:[A]^\omega\times K\to r\) be a Borel
coloring for some \(1\leq r<\omega\). Then there exist \(B\in[A]^\omega\)
and \(L\subseteq K\), with \(L\) nonempty perfect when \(K\) is perfect
and \(L=K\) when \(K\) is a singleton, such that \(c\) is constant on
\([B]^\omega\times L\).
\end{theorem}

This follows from the two-color version by identifying \([A]^\omega\)
with \([\omega]^\omega\) and a nonempty perfect \(K\) with \(2^\omega\),
and applying the theorem finitely many times. For a singleton \(K=\{x\}\),
apply the perfect-set case to the coloring \((v,y)\mapsto c(v,x)\) on
\([A]^\omega\times2^\omega\).

\begin{lemma}\label{lem:mathias}
Under \(V \models \CH\) there is \(X\subseteq 2^\omega\) of size \(\aleph_1\)
such that for each sequence \((B_n)_{n\in\omega}\in V\) of nonempty finite sets
and each Borel \(F:\omega\times 2^\omega\to\prod_n B_n\) in \(V\)
or in \(W=V[m]\), there is \(S\in V\) with
\[
 S(n)\subseteq B_n,\qquad |S(n)|\leq n+1,\qquad
 \forall j\ \forall x\in X\ \forall^\infty n\quad F(j,x)(n)\in S(n).
\]
\end{lemma}

\begin{proof}
\begin{claim}
For each sequence \((B_n)_n\) as above and each Borel
\(F:\omega\times2^\omega\to\prod_n B_n\) in \(W\), there is a
ground-model Borel map
\[
 H:[\omega]^\omega\times\omega\times2^\omega\longrightarrow\prod_n B_n
\]
such that \(F(j,x)=H(m,j,x)\) in \(W\).
\end{claim}

\begin{proof}
Below a master condition the antichains deciding a real name
reduce to countably many conditions, and \([a,A]\in G\) iff
\(m\in[a,A]\). Thus every real in \(W\) is the value at \(m\) of a
Borel map coded in \(V\).
In \(W\), the countably many fibers \(\{x:F(j,x)(n)=v\}\),
for \(j,n\in\omega\) and \(v\in B_n\), all belong to
\(\mathbf{\Sigma}^0_\alpha\) for some \(\alpha<\omega_1\).
Use a universal \(\mathbf{\Sigma}^0_\alpha\) set coded in \(V\), and read
the sequence of parameters for the fibers from \(m\) by a
ground-model Borel map. Taking the least matching value in a fixed
ordering of each \(B_n\), or a default if none matches, gives the
required total Borel map \(H\).
\end{proof}

We now work in \(V\) and prove a uniform refinement statement.

\begin{claim}\label{cl:mathias-uniform}
Fix a Mathias condition \([a,A]\), a sequence \((B_n)_n\) as above,
a Borel map \(H:[\omega]^\omega\times\omega\times2^\omega\to\prod_n B_n\),
and a sequence \((K_i)_{i\in\omega}\) of nonempty perfect subsets of
\(2^\omega\) or singletons. There exist an infinite \(A'\subseteq A\),
a nonempty perfect set \(K_i'\subseteq K_i\) for each perfect \(K_i\)
(with \(K_i'=K_i\) for each singleton), and a slalom \(S\) with
\(S(n)\subseteq B_n\) and \(|S(n)|\leq n+1\) such that
\begin{equation}\label{eq:uniform}
 \forall i,j\ \forall^\infty n\ \forall v\in[a,A']\
       \forall x\in K_i'\quad H(v,j,x)(n)\in S(n).
\end{equation}
\end{claim}

\begin{proof}
Let \(I_k=[d_k,d_{k+1})\) for \(d_k=(k+1)^2 4^k-1\).
At the beginning of step \(k\), we have constructed the following data.
\begin{enumerate}
\item An increasing sequence \((c_\ell)_{\ell<k}\) of elements of \(A\).
\item Decreasing infinite sets \(A_0\supseteq\cdots\supseteq A_k\),
all contained in \(A\), with every element of \(A_k\) above all the
chosen \(c_\ell\).
\item For each \(i\), a nonempty family \(\mathcal L_{i,k}\) of at most
\(2^k\) pairwise disjoint nonempty perfect subsets of \(K_i\) if \(K_i\)
is perfect, and \(\mathcal L_{i,k}=\{K_i\}\) if \(K_i\) is a singleton.
\item The values \(S(n)\) for \(n<d_k\), with \(S(n)\subseteq B_n\)
and \(|S(n)|\leq n+1\).
\end{enumerate}
For \(k=0\), put \(A_0=A\) and \(\mathcal L_{i,0}=\{K_i\}\) for all
\(i\). Since \(d_0=0\), this initializes the construction.

\emph{Step \(k\).}
For each \(i,j\leq k\), each \(L\in\mathcal L_{i,k}\), and each
\(t\subseteq\{c_0,\dots,c_{k-1}\}\), consider the finite Borel coloring
\[
 (v,x)\in[A_k]^\omega\times L
 \longmapsto H(a\cup t\cup v,j,x)\res I_k .
\]
Starting with \(A_k\) and the pieces of the families \(\mathcal L_{i,k}\),
process these finitely many colorings in turn. At each application of
Theorem~\ref{thm:galvin-prikry}, thin the current infinite set and refine
the current subset of the piece indexed by \((i,L)\) so that the
coloring becomes constant on their product. Further refinements preserve
the homogeneity obtained in earlier applications. Denote the final
infinite subset of \(A_k\) by \(\widehat A_k\) and the final refinement of
each processed piece by \(L^*_{i,L}\). Thus for every \(i,j,L,t\) under
consideration, the corresponding coloring is constant on
\([\widehat A_k]^\omega\times L^*_{i,L}\).
For \(n\in I_k\) let \(S(n)\) collect the \(n\)-th components of
these constant colors.

Choose \(c_k=\min\widehat A_k\) and put
\(A_{k+1}=\widehat A_k\setminus\{c_k\}\).
For each \(i\leq k\), split each perfect refinement \(L^*_{i,L}\) into
two disjoint nonempty perfect subsets of diameter at most \(2^{-k-1}\).
These subsets form \(\mathcal L_{i,k+1}\), with singletons kept as
they are. Put \(\mathcal L_{i,k+1}=\mathcal L_{i,k}\) for \(i>k\).
Each old piece contributes at most two new pieces, giving
\(|\mathcal L_{i,k+1}|\leq2^{k+1}\). Since at most \(2^k\) pieces of
each family and \(2^k\) choices of \(t\) were considered, for \(n\in I_k\)
we have
\[
 |S(n)|\leq(k+1)^2\,2^k\,2^k\leq n+1.
\]
This completes the construction of the data for step \(k+1\), since
the new values of \(S(n)\) cover \(I_k=[d_k,d_{k+1})\).

Put \(A'=\{c_k:k\in\omega\}\) and
\[
 K_i'=\bigcap_{k\in\omega}\bigcup\mathcal L_{i,k}.
\]
The successive binary splittings and the diameter bounds ensure that
\(K_i'\) is nonempty perfect whenever \(K_i\) is perfect.
Fix \(i,j\) and \(k\geq\max\{i,j\}\). Every \(v\in[a,A']\)
has the form \(a\cup t\cup w\), where
\(t\subseteq\{c_0,\dots,c_{k-1}\}\) and \(w\in[\widehat A_k]^\omega\).
Each \(x\in K_i'\) belongs to a piece of \(\mathcal L_{i,k+1}\) and hence
to the final refinement \(L^*_{i,L}\) of some \(L\in\mathcal L_{i,k}\).
Hence \(H(v,j,x)\res I_k\) is one of the constant colors used to define
\(S\), proving \eqref{eq:uniform}.
\end{proof}

By relabeling the finite sets \(B_n\) using bijections in \(V\), we may
assume that \(B_n=\{0,\ldots,b_n-1\}\) for some positive integer \(b_n\).
Taking inverse images under the bijections gives a slalom for the
original map.
Under \(\CH\), fix an enumeration
\[
 \bigl\langle ([a_\alpha,A_\alpha],(B_n^\alpha)_{n\in\omega},H_\alpha)
            :\alpha<\omega_1\bigr\rangle
\]
of all triples consisting of a Mathias condition, a sequence of sets
of the above form, and a Borel map
\(H_\alpha:[\omega]^\omega\times\omega\times2^\omega\to\prod_n B_n^\alpha\).
We recursively construct nonempty countable families \(\mathcal K_\alpha\)
of nonempty perfect sets, pairwise distinct points \(x_\alpha\in2^\omega\),
infinite sets \(A'_\alpha\subseteq A_\alpha\), and slaloms \(S_\alpha\).
For every \(\beta<\alpha<\omega_1\), require
\begin{equation}\label{eq:mathias-recursion}
 \begin{gathered}
 \bigcup\mathcal K_\alpha\subseteq\bigcup\mathcal K_\beta,\\
 \forall K\in\mathcal K_\beta\ \forall t\in2^{<\omega}\quad
 K\cap[t]\ne\varnothing\ \Longrightarrow\
 \exists L\in\mathcal K_\alpha\ (L\subseteq K\cap[t]).
 \end{gathered}
\end{equation}
Start with \(\mathcal K_0=\{2^\omega\}\).

\emph{Step \(\alpha\).}
Suppose that the families \(\mathcal K_\xi\) for \(\xi\leq\alpha\)
have been constructed and satisfy \eqref{eq:mathias-recursion}, and
that \(x_\xi,A'_\xi,S_\xi\) have been chosen for \(\xi<\alpha\).
Choose
\[
 x_\alpha\in\left(\bigcup\mathcal K_\alpha\right)
                  \setminus\{x_\xi:\xi<\alpha\}.
\]
This is possible since \(\bigcup\mathcal K_\alpha\) contains a nonempty
perfect set and \(\alpha\) is countable. Enumerate as
\((K_{\alpha,i})_{i\in\omega}\) the countable family
\[
 \{K\cap[t]:K\in\mathcal K_\alpha,\ t\in2^{<\omega},\
       K\cap[t]\ne\varnothing\}
 \ \cup\ \{\{x_\xi\}:\xi\leq\alpha\}.
\]
Apply Claim~\ref{cl:mathias-uniform} to
\(([a_\alpha,A_\alpha],(B_n^\alpha)_n,H_\alpha)\) and the sequence
\((K_{\alpha,i})_i\). Denote the resulting infinite set, slalom, and
refined sets by \(A'_\alpha\), \(S_\alpha\), and \(K'_{\alpha,i}\),
respectively. We have \(S_\alpha(n)\subseteq B_n^\alpha\) and
\(|S_\alpha(n)|\leq n+1\) for all \(n\), and
\begin{equation}\label{eq:mathias-stage}
 \forall i,j\ \forall^\infty n\ \forall v\in[a_\alpha,A'_\alpha]\
 \forall x\in K'_{\alpha,i}\quad H_\alpha(v,j,x)(n)\in S_\alpha(n).
\end{equation}
Put
\[
 \mathcal K_{\alpha+1}=\{K'_{\alpha,i}:K_{\alpha,i}\text{ is perfect}\}.
\]
This is a nonempty countable family of perfect sets.
Every member of \(\mathcal K_{\alpha+1}\) is contained in a member of
\(\mathcal K_\alpha\), and every nonempty cylinder piece \(K\cap[t]\)
of a member \(K\in\mathcal K_\alpha\) contains a member of
\(\mathcal K_{\alpha+1}\). Together with \eqref{eq:mathias-recursion}
for earlier levels, these facts give \eqref{eq:mathias-recursion} for
the new family as well.

\emph{Limit step.}
Let \(\lambda<\omega_1\) be a nonzero limit ordinal. Suppose that
\(\mathcal K_\beta,x_\beta,A'_\beta,S_\beta\) have been constructed for
all \(\beta<\lambda\). For each \(\beta<\lambda\), each
\(K\in\mathcal K_\beta\), and each \(t\in2^{<\omega}\) with
\(K\cap[t]\ne\varnothing\), we construct a nonempty perfect set
\(P_{\beta,K,t}\) contained in \(K\cap[t]\) and in
\(\bigcup\mathcal K_\gamma\) for every \(\gamma<\lambda\).

Fix such \(\beta,K,t\) and a strictly increasing sequence
\((\gamma_n)_{n\in\omega}\) cofinal in \(\lambda\), with
\(\beta<\gamma_0\). By \eqref{eq:mathias-recursion}, choose
\(P_\emptyset\in\mathcal K_{\gamma_0}\) contained in \(K\cap[t]\).
Having chosen \(P_s\in\mathcal K_{\gamma_n}\) for \(s\in2^n\), choose
for each \(s\) two disjoint cylinders of diameter at most \(2^{-n-1}\)
meeting \(P_s\). By \eqref{eq:mathias-recursion}, each of their
intersections with \(P_s\) contains a member of \(\mathcal K_{\gamma_{n+1}}\).
Call these members \(P_{s^\frown 0}\) and \(P_{s^\frown 1}\). Then
\[
 P_{\beta,K,t}=\bigcap_{n\in\omega}\bigcup_{s\in2^n}P_s
\]
is nonempty perfect by the binary splitting and the diameter bounds.
It is contained in \(P_\emptyset\subseteq K\cap[t]\) and in
\(\bigcup\mathcal K_{\gamma_n}\) for every \(n\), hence in
\(\bigcup\mathcal K_\gamma\) for every \(\gamma<\lambda\) by cofinality
and the decreasing unions. Put
\[
 \mathcal K_\lambda=\{P_{\beta,K,t}:\beta<\lambda,\ K\in\mathcal K_\beta,\
       t\in2^{<\omega},\ K\cap[t]\ne\varnothing\}.
\]
This family is nonempty countable and satisfies \eqref{eq:mathias-recursion}
with every earlier family. The construction thus proceeds to step \(\lambda\).

Put \(X=\{x_\alpha:\alpha<\omega_1\}\). The points were chosen pairwise
distinct, so \(|X|=\aleph_1\). For every \(\alpha<\omega_1\) and every
\(\xi\leq\alpha\), the singleton \(\{x_\xi\}\) occurs among the refined
sets \(K'_{\alpha,i}\). For \(\xi>\alpha\), we have
\(x_\xi\in\bigcup\mathcal K_{\alpha+1}\) by the decreasing unions.
Thus \(X\subseteq\bigcup_{i\in\omega} K'_{\alpha,i}\), and
\eqref{eq:mathias-stage} gives
\[
 \forall j\ \forall x\in X\ \forall^\infty n\
 \forall v\in[a_\alpha,A'_\alpha]\quad
 H_\alpha(v,j,x)(n)\in S_\alpha(n).
\]
For a fixed sequence \((B_n)_n\) and Borel map \(H\) in \(V\), the set
\[
 \{[a_\alpha,A'_\alpha]:\alpha<\omega_1,\
        (B_n^\alpha)_n=(B_n)_n,\ H_\alpha=H\}
\]
is dense in \(\Ma\), since the enumeration includes the triple
\(([a,A],(B_n)_n,H)\) for every condition \([a,A]\). Now given \(F\)
in \(W\), take a ground-model Borel map \(H\) with \(F(j,x)=H(m,j,x)\)
as in the first claim. By genericity, some condition
\([a_\alpha,A'_\alpha]\) in the displayed dense set belongs to \(G\).
Hence \(m\in[a_\alpha,A'_\alpha]\). The Borel assertions
\eqref{eq:mathias-stage} are absolute for their codes, so \(S=S_\alpha\)
satisfies the lemma. For \(F\in V\), take \(H(v,j,x)=F(j,x)\) and choose
any \(\alpha\) with \((B_n^\alpha)_n=(B_n)_n\) and \(H_\alpha=H\).
Then the localization given by \(S_\alpha\) holds already in \(V\).
\end{proof}

Fix \(X\) as in Lemma~\ref{lem:mathias}. For \(f\in\omega^\omega\cap V\),
take an interval partition \((I_n)_{n\in\omega}\) of \(\omega\)
with \(|I_n|=n+1\) and put
\(h(n)=\max_{i\in I_n}f(i)\).
Localize \((x\res h(n))_n\) by Lemma~\ref{lem:mathias} in \(V\)
and truncate within each block. Hence \(X\in\SN\) in \(V\).

In \(W=V[m]\), for \(C\subseteq\omega_1\), write
\(\pi_C:(2^\omega)^{\omega_1}\to(2^\omega)^C\) for the coordinate projection.
For \(A\subseteq\omega_1\), a set \(K\subseteq(2^\omega)^{\omega_1}\)
\emph{depends only on \(A\)} if \(K=\pi_A^{-1}[\pi_A[K]]\).
For \(O\subseteq2^\omega\times(2^\omega)^{\omega_1}\), write
\(O_x=\{z:(x,z)\in O\}\) and say that \(O\) \emph{depends only on \(A\)
in its second variable} if \(O_x\) depends only on \(A\) for every \(x\in2^\omega\).
Define
\[
 \QQ_X=\left\{p=(A_p,K_p,(O_j^p)_{j\in\omega})\ \middle|\
 \begin{array}{l}
 A_p\in[\omega_1]^{\leq\aleph_0},\\
 \varnothing\ne K_p\subseteq(2^\omega)^{\omega_1}\text{ is closed},\\
 K_p\text{ depends only on }A_p,\\
 O_j^p\subseteq2^\omega\times(2^\omega)^{\omega_1}\text{ is open }(j\in\omega)\\
 \quad\text{and depends only on }A_p\text{ in its second variable},\\
 \exists j\in\omega\ \exists x\in X\quad (O_j^p)_x=(2^\omega)^{\omega_1},\\
 \forall j\in\omega\ \forall x\in X\\
 \quad (O_j^p)_x\cap K_p\text{ is dense in }K_p
 \end{array}\right\}.
\]
For \(p\in\QQ_X\), call \(A_p\) its \emph{support} and put
\[
 \mathcal U_p=\{(O_j^p)_x:j\in\omega,\ x\in X\}.
\]
Call the members of \(\mathcal U_p\) the \emph{open requirements} of \(p\).
Define \(q\leq p\) by
\begin{equation}\label{eq:qorder}
 A_p\subseteq A_q,\qquad K_q\subseteq K_p,\qquad
 \forall U\in\mathcal U_p\ \exists U'\in\mathcal U_q\
                         K_q\cap U'\subseteq U .
\end{equation}
For a finite partial function \(t:\omega_1\times\omega\to2\), write
\[
 [t]=\{y\in(2^\omega)^{\omega_1}:
       y(\alpha)(n)=t(\alpha,n)\text{ for all }(\alpha,n)\in\operatorname{dom}(t)\}.
\]
These sets form a clopen basis for the product topology. If
\([t]\cap K_p\ne\varnothing\), put
\[
 p\res [t]=\bigl(A_p\cup\{\alpha:\exists n\ (\alpha,n)\in\operatorname{dom}(t)\},
                 K_p\cap [t],(O_j^p)_{j\in\omega}\bigr).
\]
For every \(U\in\mathcal U_p\), the density of \(K_p\cap U\) in \(K_p\)
implies the density of \(K_p\cap [t]\cap U\) in \(K_p\cap [t]\).
Thus \(p\res [t]\) is a condition below \(p\).

In forcing extensions of \(W\) we use the index set \(\omega_1^W\) and interpret
open sets from \(W\) as unions of the basic clopens contained in them
in \(W\), and closed sets by their open complements.
Let \(G_{\QQ}\) be a \(\QQ_X\)-generic filter over \(W\). Define the generic point
\(z\in(2^\omega)^{\omega_1^W}\) by
\[
 z(\alpha)(n)=i\quad\Longleftrightarrow\quad
 \exists p\in G_{\QQ}\quad K_p\subseteq\{y:y(\alpha)(n)=i\}
 \qquad(i\in2).
\]
For each \((\alpha,n)\), the conditions \(p\) on whose closed set
\(K_p\) the bit \(y(\alpha)(n)\) is constant are dense by the clopen
restrictions above. The value is unique because any two
conditions in \(G_{\QQ}\) have a common stronger condition in
\(G_{\QQ}\) with a nonempty closed set. For \(p\in G_{\QQ}\), every
basic clopen neighborhood \([t]\) of \(z\) meets \(K_p\). Indeed, take a
common extension in \(G_{\QQ}\) of \(p\) and finitely many conditions
deciding the bits in \(t\). Its closed set is contained in \(K_p\cap [t]\).
Hence \(z\in K_p\), using the interpretation of closed sets above.
The bit decisions also imply that \(z\) is the unique point in
\(\bigcap_{p\in G_{\QQ}}K_p\).

Write \(\dot z\) for the name of this point. We have
\begin{equation}\label{eq:z}
 p\Vdash \dot z\in K_p\cap\bigcap\mathcal U_p .
\end{equation}
It remains to verify the open requirements. For \(U\in\mathcal U_p\) and
any \(q\leq p\), \eqref{eq:qorder} gives \(U'\in\mathcal U_q\) with
\(K_q\cap U'\subseteq U\). Since \(K_q\cap U'\) is dense in \(K_q\), choose
a basic clopen \([t]\subseteq U\) meeting \(K_q\). Then \(q\res [t]\leq q\)
forces \(\dot z\in [t]\subseteq U\). Thus \(p\) forces \(\dot z\in U\)
for every \(U\in\mathcal U_p\).

\begin{lemma}\label{lem:local}
Suppose \(p\Vdash_{\QQ_X}\dot u\in\prod_n B_n\), where
\((B_n)_{n\in\omega}\in V\) is a sequence of finite sets. In \(W\) there is a slalom \(S_p\) with
\(|S_p(n)|\leq(n+1)^2\) such that each \(U\in\mathcal U_p\)
contains a basic clopen \(D\) supported on \(A_p\) satisfying
\[
 \forall l\ \exists r\leq p\
   (K_r\subseteq D\ \land\ r\Vdash\forall n<l\ \dot u(n)\in S_p(n)).
\]
\end{lemma}
\begin{proof}
Let \(L_r\) be the compact set of possible branches for \(\dot u\)
below \(r\), and enumerate basic clopens on \(A_p\) as \((D_e)_{e\in\omega}\).
Choose \(y\in L_p\) and, for each \(k\in\omega\), a condition \(p_k\leq p\)
such that
\[
 p_k\Vdash\dot u\res k=y\res k.
\]
For each pair \(k,e\in\omega\) with \(D_e\cap K_{p_k}\ne\varnothing\), choose
\(y_{k,e}\in L_{p_k\res D_e}\).
Set
\[
 e(j,k,x)=\min\{e:D_e\cap K_{p_k}\ne\varnothing,\ D_e\subseteq(O_j^p)_x\}.
\]
Fix \(e_0\in\omega\) with \(D_{e_0}=(2^\omega)^{\omega_1}\).
If the set in the minimum is empty, put \(e(j,k,x)=e_0\).
For \(x\in X\), put \(U=(O_j^p)_x\in\mathcal U_p\).
Since \(p_k\leq p\), \eqref{eq:qorder} gives \(U'\in\mathcal U_{p_k}\)
such that \(K_{p_k}\cap U'\subseteq U\). The set \(K_{p_k}\cap U'\)
is dense in the nonempty set \(K_{p_k}\), so choose \(z\in K_{p_k}\cap U'\).
Since \(U\) is open and depends only on \(A_p\), there is a basic clopen
\(D_e\) on \(A_p\) with \(z\in D_e\subseteq U\). Thus the set in the
minimum is nonempty.
For each \(j,k\), the map
\(x\mapsto e(j,k,x)\) is Borel by compactness of \(D_e\) and openness
of \(O_j^p\). Apply Lemma~\ref{lem:mathias}
to \((y_{k,e(j,k,x)}(n))_{1\leq k\leq n}\in B_n^n\).
For its slalom \(L\), put
\[
 S_p(n)=\{y(n)\}\cup\bigcup_{a\in L(n)}\ran(a),
 \qquad |S_p(n)|\leq1+n(n+1).
\]
For \(U=(O_j^p)_x\), choose \(k\geq1\) such that
\[
 (y_{i,e(j,i,x)}(n))_{1\leq i\leq n}\in L(n)
 \qquad(n\geq k).
\]
Then \(y_{k,e(j,k,x)}\in\prod_n S_p(n)\),
using agreement with \(y\) below \(k\). Take \(D=D_{e(j,k,x)}\).
By the definition of \(e(j,k,x)\), we have \(D\subseteq U\).
Fix \(l\in\omega\). Since \(y_{k,e(j,k,x)}\in L_{p_k\res D}\),
choose \(r\leq p_k\res D\) such that
\[
 r\Vdash\dot u\res l=y_{k,e(j,k,x)}\res l.
\]
Then \(r\leq p\) and \(K_r\subseteq K_{p_k}\cap D\subseteq D\).
Since \(y_{k,e(j,k,x)}\in\prod_n S_p(n)\), we have
\[
 r\Vdash\forall n<l\quad\dot u(n)\in S_p(n).
\]
\end{proof}

\begin{lemma}\label{lem:tree-q}
The forcing \(\QQ_X\) is proper, localizes names for elements of \(\prod_n B_n\)
to width \((n+1)^3\) in \(W\) for each sequence \((B_n)_{n\in\omega}\in V\)
of finite sets, and forces \(\check X\in\SN\).
\end{lemma}

\begin{proof}
We prove three statements simultaneously.
Fix \(p\in\QQ_X\) and a \(\QQ_X\)-name \(\dot u\) such that
\(p\Vdash\dot u\in\prod_n B_n\), where \((B_n)_{n\in\omega}\in V\) is
a sequence of finite sets. Let \(\dot f\) be a \(\QQ_X\)-name with
\(p\Vdash\dot f\in\omega^\omega\).
Fix a sufficiently large regular cardinal \(\theta\) in \(W\) and a countable
\(M\prec H(\theta)^W\) containing \(\QQ_X,p,\dot u,\dot f,(B_n)_{n\in\omega}\).
Let \(\delta=M\cap\omega_1\) and fix a compatible
metric on \((2^\omega)^\delta\). Enumerate the
open dense sets in \(M\) as \(D_n\).
Take an injection \(N:\omega^{<\omega}\to\omega\) increasing
on proper extension, with \(N(\varnothing)=0\).
We recursively construct conditions \(p_s\in M\cap\QQ_X\) for
\(s\in\omega^{<\omega}\), starting with \(p_\varnothing=p\).
At each node \(s\in\omega^{<\omega}\), apply Lemma~\ref{lem:local} to
\(p_s\) to obtain a slalom \(S_s\), and enumerate its witnessing
clopens as \((E_{s,j})_{j\in\omega}\). For each \(i\in\omega\), put
\(t=s^\frown i\) and choose a condition \(p_t\) and \(k_t\in\omega\) with
\(K_{p_t}\subseteq E_{s,i}\) and
\[
 \begin{gathered}
 p_t\leq p_s,\qquad p_t\in M\cap D_{|s|},\qquad
 p_t\Vdash\dot f(|s|)=k_t,\\
 p_t\Vdash\dot u(n)\in S_s(n)\quad(n<N(t)),\qquad
 \diam\bigl(\pi_\delta[K_{p_t}]\bigr)\leq2^{-|t|}.
 \end{gathered}
\]
Indeed, by Lemma~\ref{lem:local} and density, first choose \(r\leq p_s\) in
\(D_{|s|}\) with \(K_r\subseteq E_{s,i}\), forcing \(\dot f(|s|)=k_t\)
and deciding \(\dot u\res N(t)\) as a vector in \(\prod_{n<N(t)}S_s(n)\).
Since \(A_{p_s}\subseteq M\) and each \(B_n\) is a finite set in \(M\),
the clopen code, the finite vector and \(k_t\) belong to \(M\), so
elementarity gives such an \(r\in M\).
By compatibility of the metric with the product topology, choose a basic
clopen \([a]\) supported on \(\delta\) meeting \(K_r\) such that
\(\diam(\pi_\delta[[a]])\leq2^{-|t|}\).
As \(a\) is a finite partial function on \(\delta\times\omega\), we have
\(a\in M\). Put \(p_t=r\res[a]\). Then \(p_t\in M\) and
\(K_{p_t}=K_r\cap[a]\) gives the diameter bound. Since \(D_{|s|}\) is open
and \(p_t\leq r\), all the other requirements are preserved.

By Lemma~\ref{lem:local}, for each \(U\in\mathcal U_{p_s}\) there is
\(i\in\omega\) such that \(E_{s,i}\subseteq U\). By construction,
\(K_{p_{s^\frown i}}\subseteq E_{s,i}\subseteq U\). Therefore
\[
 \forall U\in\mathcal U_{p_s}\ \exists i\in\omega\quad K_{p_{s^\frown i}}\subseteq U.
\]

For each infinite branch \(\eta\in\omega^\omega\), the sequence
\((\pi_\delta[K_{p_{\eta\res n}}])_{n\in\omega}\) consists of decreasing
nonempty compact sets whose diameters tend to zero.
Let \(z_\eta\in(2^\omega)^\delta\) be their unique common point, so that
\[
 \{z_\eta\}=\bigcap_n\pi_\delta[K_{p_{\eta\res n}}].
\]
Define the binary sequence \(e(\eta)\in2^\omega\) by
\[
 e(\eta)=0^{\eta(0)}1\,0^{\eta(1)}1\cdots.
\]
Choose \(\beta\in\omega_1\setminus\delta\) and define \(A_q\) and the
closed set \(K_q\) depending only on \(A_q\) by
\[
 \begin{gathered}
 A_q=\delta\cup\{\beta\},\qquad
 \pi_{A_q}[K_q]=\overline{\{(z_\eta,e(\eta)):\eta\in\omega^\omega\}}.
 \end{gathered}
\]
For each \(s\in\omega^{<\omega}\), define the clopen set
\[
 C_s=\{z\in(2^\omega)^{\omega_1}:
 z(\beta)\in[0^{s(0)}1\cdots0^{s(|s|-1)}1]\}.
\]

\begin{claim}\label{cl:tree-inclusion}
For every \(s\in\omega^{<\omega}\), we have \(K_q\cap C_s\subseteq K_{p_s}\).
\end{claim}

\begin{proof}
Fix \(s\in\omega^{<\omega}\).
Since \(p_s\in M\) and \(A_{p_s}\) is countable, we have
\(A_{p_s}\subseteq M\cap\omega_1=\delta\). In particular, \(K_{p_s}\)
depends only on \(\delta\). Fix \(z\in K_q\cap C_s\). By the definition
of \(K_q\) and since \(C_s\) is clopen, we have
\[
 (z\res\delta,z(\beta))\in
 \overline{\{(z_\eta,e(\eta)):\eta\in\omega^\omega,\ s\subseteq\eta\}}.
\]
For every \(\eta\in\omega^\omega\) extending \(s\), the definition of
\(z_\eta\) gives \(z_\eta\in\pi_\delta[K_{p_s}]\), so
\[
 \{(z_\eta,e(\eta)):\eta\in\omega^\omega,\ s\subseteq\eta\}
 \subseteq\pi_\delta[K_{p_s}]\times2^\omega.
\]
Since \(\pi_\delta[K_{p_s}]\) is compact and hence closed, the right-hand
side is closed and contains the closure of the left-hand side. Thus
\(z\res\delta\in\pi_\delta[K_{p_s}]\).
As \(K_{p_s}\) depends only on \(\delta\), we have \(z\in K_{p_s}\),
proving \(K_q\cap C_s\subseteq K_{p_s}\).
\end{proof}

\begin{claim}\label{cl:tree-open}
Let \(H\) be a nonempty relatively open subset of \(\pi_{A_q}[K_q]\).
For every \(\eta\in\omega^\omega\) with \((z_\eta,e(\eta))\in H\) and all
sufficiently large \(n\), we have
\[
 (z_\eta,e(\eta))\in\pi_{A_q}[K_q\cap C_{\eta\res n}]\subseteq H.
\]
\end{claim}

\begin{proof}
Fix such an \(\eta\) and choose open neighborhoods \(O_\delta\) of
\(z_\eta\) and \(O_\beta\) of \(e(\eta)\) such that
\[
 (O_\delta\times O_\beta)\cap\pi_{A_q}[K_q]\subseteq H.
\]
For sufficiently large \(n\), putting \(t=\eta\res n\), we have
\(\pi_\delta[K_{p_t}]\subseteq O_\delta\), since it contains \(z_\eta\)
and has diameter at most \(2^{-n}\). Also
\[
 [0^{t(0)}1\cdots0^{t(n-1)}1]\subseteq O_\beta.
\]
By Claim~\ref{cl:tree-inclusion}, we have \(K_q\cap C_t\subseteq K_{p_t}\), so
we obtain
\[
 (z_\eta,e(\eta))\in\pi_{A_q}[K_q\cap C_t]
 \subseteq (O_\delta\times O_\beta)\cap\pi_{A_q}[K_q]\subseteq H.
\]
\end{proof}

Define \(\mathcal U_q\) to consist of the open requirements
\[
 \bigcup_{|s|=n}C_s\quad(n\in\omega),\qquad
 ((2^\omega)^{\omega_1}\setminus C_s)\cup U
 \quad(s\in\omega^{<\omega},\ U\in\mathcal U_{p_s}).
\]
To obtain these requirements, enumerate the open sets
\[
 2^\omega\times\bigcup_{|s|=n}C_s\quad(n\in\omega),
\]
and
\[
 \bigl(2^\omega\times((2^\omega)^{\omega_1}\setminus C_s)\bigr)
 \cup O_j^{p_s}\quad(s\in\omega^{<\omega},\ j\in\omega)
\]
as \((O_j^q)_{j\in\omega}\).

\begin{claim}
The tuple \(q=(A_q,K_q,(O_j^q)_{j\in\omega})\) is a condition in
\(\QQ_X\), and
\[
 q\leq p,\qquad q\res C_s\leq p_s\quad(s\in\omega^{<\omega}).
\]
\end{claim}

\begin{proof}
By construction, \(A_q\) is countable and \(K_q\) is a nonempty closed
set depending only on \(A_q\).
The sets \(O_j^q\) are open and depend only on \(A_q\) in their second variable,
and the requirement for \(n=0\) is the whole space.
Since \(K_q\) and the requirements depend only on \(A_q\), it suffices
to verify density in \(\pi_{A_q}[K_q]\).
For each \(n\in\omega\), every branch point \((z_\eta,e(\eta))\) belongs to
\(\pi_{A_q}[K_q\cap C_{\eta\res n}]\), so the density of the branch points
gives the density of the first type of requirement.

For the second type, fix \(s\in\omega^{<\omega}\), \(U\in\mathcal U_{p_s}\)
and a nonempty relatively open set \(H\subseteq\pi_{A_q}[K_q]\).
If \(H\) meets \(\pi_{A_q}[K_q\setminus C_s]\), it already meets the
projection of the requirement. Otherwise \(H\subseteq\pi_{A_q}[K_q\cap C_s]\).
Choose a branch point \((z_\eta,e(\eta))\in H\), so \(s\subseteq\eta\).
By Claim~\ref{cl:tree-open}, for a sufficiently long initial segment \(t\) of \(\eta\)
extending \(s\), we have \(\pi_{A_q}[K_q\cap C_t]\subseteq H\).
Since \(p_t\leq p_s\), by \eqref{eq:qorder} choose
\(U'\in\mathcal U_{p_t}\) with \(K_{p_t}\cap U'\subseteq U\).
By the construction of the tree, choose \(i\in\omega\) with
\(K_{p_{t^\frown i}}\subseteq U'\). By Claim~\ref{cl:tree-inclusion} and
since \(p_{t^\frown i}\leq p_t\),
\[
 K_q\cap C_{t^\frown i}\subseteq K_{p_{t^\frown i}}
 \subseteq K_{p_t}\cap U'\subseteq U.
\]
The set \(K_q\cap C_{t^\frown i}\) is nonempty, since any branch extending
\(t^\frown i\) gives a point in its projection.
Also \(C_{t^\frown i}\subseteq C_t\), so
\(\pi_{A_q}[K_q\cap C_{t^\frown i}]\) is contained in
\(H\cap\pi_{A_q}[K_q\cap U]\), proving the required density.
Thus \(q\) is a condition.

Now fix \(s\in\omega^{<\omega}\). Since \(K_q\cap C_s\ne\varnothing\),
the clopen restriction \(q\res C_s\) is a condition. We have
\(A_{p_s}\subseteq\delta\subseteq A_q\), and by Claim~\ref{cl:tree-inclusion},
\(K_{q\res C_s}=K_q\cap C_s\subseteq K_{p_s}\).
For each \(U\in\mathcal U_{p_s}\), put
\[
 U'=((2^\omega)^{\omega_1}\setminus C_s)\cup U
 \in\mathcal U_q=\mathcal U_{q\res C_s}.
\]
Then \(K_{q\res C_s}\cap U'\subseteq U\). By \eqref{eq:qorder},
\(q\res C_s\leq p_s\). Since \(C_\varnothing=(2^\omega)^{\omega_1}\)
and \(p_\varnothing=p\), the case \(s=\varnothing\) gives \(q\leq p\).
\end{proof}

Fix \(n\in\omega\) and \(r\leq q\). Since
\(\bigcup_{|s|=n+1}C_s\in\mathcal U_q\), by \eqref{eq:qorder} there is
\(U'\in\mathcal U_r\) such that
\[
 K_r\cap U'\subseteq\bigcup_{|s|=n+1}C_s.
\]
As \(K_r\cap U'\) is dense in the nonempty set \(K_r\), there is some
\(s\in\omega^{n+1}\) with \(K_r\cap C_s\ne\varnothing\).
Then the clopen restriction \(r\res C_s\) is a condition. By
\eqref{eq:qorder}, we have
\[
 r\res C_s\leq r,\qquad
 r\res C_s\leq q\res C_s\leq p_s\in M\cap D_n.
\]
Thus \(\{q\res C_s:|s|=n+1\}\) is predense below \(q\), and so is
\(M\cap D_n\). Since this holds for every \(n\in\omega\), \(q\) is an
\(M\)-generic condition. This proves properness.

At each level, the sets \(C_s\) are pairwise disjoint, and
\(C_t\subseteq C_s\) whenever \(s\subseteq t\). By the predensity just
proved, any generic filter containing \(q\) contains exactly one
\(q\res C_s\) at each level. The corresponding nodes form an infinite
branch, and the filter also contains \(p_s\) for each node \(s\) on this
branch. For
\(N(s)\leq n<N(s^\frown i)\) on the generic branch the edge
captures \(\dot u(n)\) in \(S_s(n)\). Therefore
\[
 q\Vdash\forall n\ \dot u(n)\in T(n),\qquad
 T(n)=\bigcup_{N(s)\leq n}S_s(n),\qquad |T(n)|\leq(n+1)^3.
\]

We now extend \(q\) to obtain the strong measure zero cover for \(\dot f\).
Choose \(\gamma\in\omega_1\setminus A_q\) and identify
the factor \(2^\omega\) at coordinate \(\gamma\) with \((2^\omega)^\omega\).
Under this identification, write \(z(\gamma)=(w_n(z))_{n\in\omega}\)
for each \(z\in(2^\omega)^{\omega_1}\). These coordinates are free on
\(K_q\). In particular, \((w_n(\dot z))_{n\in\omega}\) denotes the sequence
of names for the resulting coordinates of the generic point.
For each \(l\in\omega\), define an open set
\(O_l^*\subseteq 2^\omega\times(2^\omega)^{\omega_1}\) by its sections
\[
 (O_l^*)_x=\bigcup_{n\geq l}\ \bigcup_{|s|=n+1}
 \bigl(C_s\cap\{z:w_n(z)\res k_s=x\res k_s\}\bigr)
 \qquad(x\in2^\omega).
\]
These sets depend only on \(\{\beta,\gamma\}\) in their second variable.
Let \(q'=(A_q\cup\{\gamma\},K_q,(O_j^{q'})_{j\in\omega})\), where
\[
 O_{2j}^{q'}=O_j^q,\qquad O_{2j+1}^{q'}=O_j^*
 \quad(j\in\omega).
\]
To verify that \(q'\) is a condition, it remains to show that
\((O_l^*)_x\cap K_q\) is dense in \(K_q\) for each \(l\in\omega\) and \(x\in X\).
Fix \(l\in\omega\), \(x\in X\), and a basic open set \(B\) with
\(B\cap K_q\ne\varnothing\). Under the identification of the \(\gamma\)-factor
with \((2^\omega)^\omega\), choose a basic open set \(B_0\subseteq B\)
meeting \(K_q\) which restricts only finitely many of the coordinates \(w_j\).
Choose \(n\geq l\) outside this finite set of indices.
Since \(\bigcup_{|s|=n+1}C_s\in\mathcal U_q\), its intersection with
\(K_q\) is dense in \(K_q\). Therefore there are
\(s\in\omega^{n+1}\) and \(y\in B_0\cap K_q\cap C_s\).
Define \(y'\in(2^\omega)^{\omega_1}\) by
\[
 y'(\alpha)=y(\alpha)\quad(\alpha\ne\gamma),\qquad
 w_j(y')=\begin{cases}
 x & (j=n),\\
 w_j(y) & (j\ne n).
 \end{cases}
\]
Since \(B_0\) leaves \(w_n\) unrestricted and both \(K_q\) and \(C_s\)
depend only on \(A_q\), we have \(y'\in B_0\cap K_q\cap C_s\).
Moreover, \(w_n(y')\res k_s=x\res k_s\), so
\[
 y'\in B\cap K_q\cap(O_l^*)_x.
\]
Thus \((O_l^*)_x\cap K_q\) is dense in \(K_q\), and \(q'\) is a condition.
Since \(\mathcal U_q\subseteq\mathcal U_{q'}\), we have \(q'\leq q\)
by \eqref{eq:qorder}.

Let \(G_{\QQ}\) be a generic filter over \(W\) containing \(q'\), and put
\(z=\dot z[G_{\QQ}]\) and \(f=\dot f[G_{\QQ}]\).
Fix \(x\in X\) and \(l\in\omega\). By \eqref{eq:z}, we have
\(z\in(O_l^*)_x\), so there are \(n\geq l\) and \(s\in\omega^{n+1}\) with
\[
 z\in C_s,\qquad w_n(z)\res k_s=x\res k_s.
\]
Since \(q\in G_{\QQ}\), the predensity proved above gives
\(t\in\omega^{n+1}\) with \(q\res C_t\in G_{\QQ}\). Then \eqref{eq:z} gives
\(z\in K_{q\res C_t}\subseteq C_t\). As \(z\in C_s\) and the sets at
this level are pairwise disjoint, we have \(t=s\).
Hence \(p_s\in G_{\QQ}\), so \(f(n)=k_s\).
As \(l\) was arbitrary, we obtain
\[
 q'\Vdash\forall x\in\check X\quad\exists^\infty n\
                   w_n(\dot z)\res\dot f(n)=x\res\dot f(n).
\]
This construction works for any \(p,\dot f\). Apply \eqref{eq:sn}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:counter}]
Take \(\PP=\Ma*\dot{\QQ}_X\). Properness holds at both stages
and the first adds a dominating real. For a sequence \((B_n)_{n\in\omega}\in V\)
of finite bounds, the \(\QQ_X\)-slalom \(T\) has
\(T(n)\in[B_n]^{\leq(n+1)^3}\). Localize \(T\) by Mathias
forcing to width \(n+1\) in \(V\). The unions of the resulting
possibilities have size at most \((n+1)^4\). Blocking gives
the Laver property. Lemma~\ref{lem:tree-q} gives the cover.
\end{proof}

\section{Zapletal's club-shooting forcing}

Zapletal's \(P_S\) adds a club in \(\omega_1\) with finite
intersection with every ground-model set of order type \(\omega\)
\cite[Lemma 4.2.16]{zapletal}. We ask whether this avoidance can
play the role of a Laver real in an iteration proof of \(\BC\).
Using an auxiliary Laver extension, we prove the Laver property
and single-stage destruction of old uncountable strong measure
zero sets for \(P_S\), and deduce \(\BC\) in its iteration.

For \(P_S\) of Definition~\ref{def:zapletal}, we use properness and Borel
reading of names from the generic function. If \(G\subseteq P_S\) is
\(V\)-generic, write \(F:\omega_1\to\omega_1\) for its generic function
and \(\dot F\) for the name. Then \(B\in G\) iff \(F\res\alpha(B)\in B\)
\cite[Lemmas 4.2.5, 4.2.7, 4.2.13--4.2.16]{zapletal}.
For a condition \(B\subseteq\mathcal F_\delta\) and a Borel \(E\subseteq B\),
\begin{equation}\label{eq:error}
 B\Vdash \dot F\res\delta\notin E\quad\text{implies}\quad E\in J_\delta ,
\end{equation}
as a positive \(E\) itself forces membership in \(E\).

For countable nonzero limit \(\beta\), fix a bijection
\(e_\beta:\omega\to\beta\) and a cofinal sequence
\(\lambda_\beta:\omega\to\beta\) increasing from \(0\). For
\(h\in\omega^\omega\) and \(f\in\mathcal F_\beta\), put
\[
 \begin{split}
 A_\beta(h)&=\bigcup_n\left(\{\lambda_\beta(n)\}\cup
   \bigl(e_\beta[h(n)]\cap[\lambda_\beta(n),\lambda_\beta(n+1))\bigr)\right),\\
 D_\beta(f)(n)&=e_\beta^{-1}\bigl(\min(\ran(f)\setminus\lambda_\beta(n))\bigr).
 \end{split}
\]
Here \(e_\beta[k]\) is the image of the first \(k\) integers.

\begin{lemma}\label{lem:z-basic}
Let \(\beta\) be a countable nonzero limit ordinal. For
\(h,k\in\omega^\omega\) and \(f\in\mathcal F_\beta\), the following hold.
\begin{enumerate}
\item \(\ot(A_\beta(h))=\omega\).
\item If \(h\leq^* k\), then \(A_\beta(h)\subseteq^* A_\beta(k)\).
\item
We can fix a family \(\langle h_a:a\subseteq\beta,\ \ot(a)=\omega,\ \sup a=\beta\rangle\)
in \(\omega^\omega\) such that \(a\subseteq A_\beta(h_a)\) for every such \(a\).
\item If \(h\) is increasing and \(|\ran(f)\cap A_\beta(h)|<\aleph_0\),
then \(h\leq^*D_\beta(f)\).
\end{enumerate}
\end{lemma}

\begin{proof}
Each interval \([\lambda_\beta(n),\lambda_\beta(n+1))\) contributes
finitely many points to \(A_\beta(h)\), including \(\lambda_\beta(n)\).
This gives (1). If \(h\leq^* k\), then \(e_\beta[h(n)]\subseteq e_\beta[k(n)]\)
for all sufficiently large \(n\), which gives (2).

For (3), each intersection \(a\cap[\lambda_\beta(n),\lambda_\beta(n+1))\)
is finite, so choose \(h_a(n)\) large enough that \(e_\beta[h_a(n)]\)
contains this intersection.

For (4), put \(x_n=\min(\ran(f)\setminus\lambda_\beta(n))\).
Since \(f\) is strictly increasing from \(\beta\) into \(\beta\),
its range is cofinal in \(\beta\), so this minimum exists.
Since \(\ran(f)\cap A_\beta(h)\) is finite and \(\lambda_\beta\) is cofinal,
choose \(n_0\) such that
\(\ran(f)\cap A_\beta(h)\subseteq\lambda_\beta(n_0)\).
For every \(n\geq n_0\), we have \(x_n\geq\lambda_\beta(n)\), and hence
\(x_n\notin A_\beta(h)\). Let \(m\geq n\) be such that
\(\lambda_\beta(m)\leq x_n<\lambda_\beta(m+1)\).
By the definition of \(A_\beta(h)\), it follows that
\(x_n\notin e_\beta[h(m)]\), so \(e_\beta^{-1}(x_n)\geq h(m)\).
Since \(h\) is increasing,
\[
 D_\beta(f)(n)=e_\beta^{-1}(x_n)\geq h(m)\geq h(n).
\]
This holds for all \(n\geq n_0\), so \(h\leq^*D_\beta(f)\).
\end{proof}

\begin{lemma}\label{lem:z-selection}
Let \(B\subseteq\mathcal F_\delta\) be a condition and let \(\ell\)
be an increasing Laver real over \(V\). In \(V[\ell]\)
there is \(f\in B\) outside every old Borel \(E\in J_\delta\), with
\[
 \ell\leq^*D_\beta(f\res\beta)
 \quad\text{for nonzero limit }\beta\leq\delta
                       \text{ with }f\res\beta\in\mathcal F_\beta .
\]
\end{lemma}

\begin{proof}
Positivity of \(B\) is the \(\Pi^1_2\) assertion
\[
 \forall (a_n)_n\in\{a\subseteq\delta:\ot(a)=\omega\}^\omega\
 \exists f\in B\ \forall n\quad |\ran(f)\cap a_n|<\aleph_0.
\]
In \(V[\ell]\) apply it to the countably many \(A_\beta(\ell)\)
for nonzero limits \(\beta\leq\delta\). Fix \(f\in B\) such that
\[
 |\ran(f)\cap A_\beta(\ell)|<\aleph_0
 \quad\text{for every nonzero limit }\beta\leq\delta.
\]
For \(a\in V\) with \(a\subseteq\delta\) and \(\ot(a)=\omega\),
take \(h_a\) in \(V\) as in Lemma~\ref{lem:z-basic} and use
\(a\subseteq A_{\sup a}(h_a)\subseteq^* A_{\sup a}(\ell)\).
It follows that \(|\ran(f)\cap a|<\aleph_0\), so \(f\notin H_a^\delta\)
for every such \(a\).
For any Borel \(E\in J_\delta\) in \(V\), choose in \(V\) a sequence
\((a_n)_n\) of such sets with \(E\subseteq\bigcup_n H_{a_n}^\delta\).
This Borel inclusion remains true in \(V[\ell]\) by absoluteness,
so \(f\notin E\).

For every nonzero limit \(\beta\leq\delta\) with
\(f\res\beta\in\mathcal F_\beta\), we have
\[
 |\ran(f\res\beta)\cap A_\beta(\ell)|
 \leq |\ran(f)\cap A_\beta(\ell)|<\aleph_0.
\]
By Lemma~\ref{lem:z-basic}(4), \(\ell\leq^*D_\beta(f\res\beta)\).
\end{proof}

\begin{theorem}\label{thm:zap}
The forcing \(P_S\) has the Laver property and forces
\(\check X\notin\SN\) for every uncountable \(X\subseteq 2^\omega\)
in \(V\). Over \(\CH\) its \(\omega_2\)-stage iteration forces
\(\BC\).
\end{theorem}

\begin{proof}
Fix an increasing Laver real \(\ell\) over \(V\). For the Laver property,
start with a condition forcing \(\dot u\in\prod_n B_n\), where
\((B_n)_{n\in\omega}\in V\) is a sequence of finite sets. By Borel reading of names and
\eqref{eq:error}, take a refinement \(B\) of height \(\delta\) and a
Borel map \(H:B\to\prod_n B_n\) in \(V\) such that
\(B\Vdash\dot u=H(\dot F\res\delta)\). Apply Lemma~\ref{lem:z-selection} to \(B\) and
\(\ell\) to choose \(f\in B\) in \(V[\ell]\). The Laver property
of \(\LL\) gives a slalom \(S\in V\) of width \(2^n\) for \(H(f)\).
Then \(\{g\in B:\forall n\ H(g)(n)\in S(n)\}\) is positive
because it contains \(f\). This condition forces
\(H(\dot F\res\delta)(n)\in S(n)\) for all \(n\).

Fix an uncountable \(X\subseteq2^\omega\) in \(V\). Below a condition of
height \(\alpha\), use lengths \(D_\alpha(\dot F\res\alpha)(n)\).
Suppose a stronger condition forces that there is a sequence
of basic clopen sets \(([\sigma_n])_n\) such that
\(|\sigma_n|=D_\alpha(\dot F\res\alpha)(n)\) for all \(n\) and
each point of \(X\) belongs to infinitely many of these sets.
Read the cover by \(H':B'\to(2^{<\omega})^\omega\) on a refinement \(B'\)
of height \(\delta'\geq\alpha\). Apply Lemma~\ref{lem:z-selection} to
\(B'\) and \(\ell\) to choose \(g\in B'\) in \(V[\ell]\).
By \eqref{eq:error}, for each \(x\in X\) the sets
\[
 \{f\in B':x\notin[H'(f)]_\infty\},\qquad
 \{f\in B':\exists n\ |H'(f)_n|\ne D_\alpha(f\res\alpha)(n)\}
\]
belong to \(J_{\delta'}\). The selected \(g\) avoids them all, so
\[
 X\subseteq[H'(g)]_\infty,\qquad
 |H'(g)_n|=D_\alpha(g\res\alpha)(n)\geq \ell(n)\quad\text{eventually}.
\]
The inequality follows from Lemma~\ref{lem:z-selection}, since \(B'\)
refines the original condition of height \(\alpha\) and hence
\(g\res\alpha\in\mathcal F_\alpha\).
Truncate to lengths \(\ell(n)\), contradicting \eqref{eq:laver-cover}.

Under \(\CH\), \(|P_S|\leq\aleph_1\) by counting Borel codes.
Reflect a subset of size \(\aleph_1\) to an intermediate stage.
The next stage takes it outside \(\SN\), and the tail preserves
this by the Laver property \cite[Lemma 2.20]{woh}.
\end{proof}

\section{Strongly meager sets in the Laver model}

Bartoszy\'nski and Shelah ruled out strongly meager sets of size
\(\mathfrak c\) in the Laver model \cite{bs}. Wohofsky asked whether
the model satisfies \(\dBC\) \cite[Question 3.33]{woh}. We answer
negatively by using fusion and a \(\CH\) recursion to construct a
ground-model set of size \(\aleph_1\). Every null set in the final
model is disjoint from some translate of this set.

\begin{theorem}\label{thm:dBC}
Assume \(\CH\). There is \(X\subseteq 2^\omega\) of size \(\aleph_1\)
such that the \(\omega_2\)-stage Laver iteration forces
\(\check X\in\SM\). Thus the Laver model satisfies \(\neg\dBC\).
\end{theorem}

\subsection{A fusion for closed sets}

For probabilities \((\nu_i)_{i\in\omega}\) on \(2^\omega\), define the
space \(D\) and its weak-star tests \(I_{i,j,a}\) by
\[
 D=\prod_{i\in\omega,\ j\geq1}
         \{u\in L^\infty(\nu_i):0\leq u\leq1\},\qquad
 I_{i,j,a}(u)=\int_{[a]}u_{ij}\,d\nu_i \quad(a\in2^{<\omega}).
\]
Each component is a measure dominated by \(\nu_i\), giving
compactness. Fix a compatible metric \(d\) for this topology on \(D\).
Clopen step approximation in \(L^1\) makes
multiplication by a fixed element continuous. The relation
\begin{equation}\label{eq:squareclosed}
 R_D=\{(u,v):v\geq u^2\}
\end{equation}
is closed, by the tests for \(v\geq 2ru-r^2\) at rational
\(r\in[0,1]\). For each test \(I=I_{i,j,a}\), \(I(u)>0\) gives \(I(u^2)>0\).

Let \(\dot{\mathbb R}\) be an \(\LL\)-name for a forcing notion and let
\((T,\dot r)\in\LL*\dot{\mathbb R}\) force \(\dot u\in D\). Let
\(A\subseteq T\) be finite, rooted at \(\stem(T)\) and closed
under predecessors above the stem. An \emph{exit} at \(s\in A\)
is \(s^\frown m\in T\setminus A\). There is a refinement preserving
\(A\), with labels \(\lambda_s\in D\) satisfying
\begin{equation}\label{eq:exit}
 \forall\varepsilon>0\ \forall^\infty m\text{ among the exits at }s
 \quad (T_{s^\frown m},\dot r)\Vdash d(\dot u,\lambda_s)<\varepsilon .
\end{equation}
Indeed, use a finite \(1/(m+1)\)-net on exit \(m\). Strengthen the
tail into a net ball and purely decide its index on the exit cone.
Retain a convergent subsequence at each \(s\) and paste the tail
names. Put \(v=\prod_{s\in A}\lambda_s\). For any finite family of
tests with \(I(v)>0\), delete finitely many exits at each \(s\) to
force \(I(\dot u)>0\), keeping the labels.

\begin{lemma}\label{lem:perfect}
Let \(\PP_\delta\) be a Laver iteration for \(\delta<\omega_1\).
Let \(P_i\subseteq2^\omega\) be perfect, with nonatomic probabilities
\(\nu_i\) supported on \(P_i\). Suppose, for \(i\in\omega,\ j\geq1\),
\[
 p\Vdash \dot K_{ij}\subseteq P_i\text{ is closed},\qquad
 p\Vdash \nu_i(\dot K_{ij})\geq1-2^{-j}.
\]
There are \(q\leq p\), nonempty perfect \(Q_i\subseteq P_i\)
in \(V\), and \(j_i\geq1\) with
\(q\Vdash\forall i\ Q_i\subseteq\dot K_{i,j_i}\).
\end{lemma}

\begin{proof}
For \(\delta=0\) use perfect subsets of positive closed sets.
Otherwise take endpoints \(0=\alpha_0<\cdots<\alpha_r=\delta\).
In \([\alpha_k,\alpha_{k+1})\) preserve a finite tree \(A_k\)
at coordinate \(\alpha_k\), named over the preceding stages,
with fixed finite size. Start with one interval and its stem.
Apply \eqref{eq:exit} backwards from \(u_r=(1_{\dot K_{ij}})_{ij}\):
\begin{equation}
 u_k=\prod_{s\in A_k}\lambda_{k,s}\in V[G_{\alpha_k}],
 \qquad
 \int(1-(u_0)_{ij})\,d\nu_i\leq 2^{-j}\prod_{k<r}|A_k|.
 \label{eq:mass}
\end{equation}
The bound follows from \(1-\prod_l w_l\leq\sum_l(1-w_l)\)
at each interval.

\begin{enumerate}
\item Insert \(\beta\in(\alpha_k,\alpha_{k+1})\) with just its stem.
The label from the new right interval belongs to each closed
ball forced to contain the old input on a preceding exit cone. Thus \eqref{eq:exit}
holds in the left interval with the old labels, keeping \(u_0\).
\item Add a successor at \(s\in A_k\). Apply \eqref{eq:exit} on
each candidate exit \(s^\frown m\) with that node as stem.
The candidate label \(\rho_m\) converges to \(\lambda_{k,s}\).
Use the selected refinement only in that cone. For \(h=u_k\),
\[
 h'_m=h\rho_m\ \longrightarrow\ h\lambda_{k,s}\geq h^2 .
\]
For \(k=0\), take \(m\) large enough for the finite list of
positive tests. For \(k>0\), let \(l\) be the exit index in the
preceding interval and choose there, as a name at \(\alpha_k\),
\(m\) with \(d(h'_m,h\lambda_{k,s})<1/(l+1)\). Reapply
\eqref{eq:exit} backwards starting with \(h'_m\). At the preceding
exit limits the old and new labels lie in \(R_D\), by the error
bound and \eqref{eq:squareclosed}. Multiplication and closedness
give at each earlier interval
\[
 u'_{k-1}\geq u_{k-1}^2,\quad \ldots,\quad u'_0\geq u_0^2.
\]
Thus all positive tests on the list are retained.
\item With \(I_{i,j,a}(u_0)>0\) on the list, proceed forwards.
At each interval delete finitely many exits per node to
force \(I_{i,j,a}(u_{k+1})>0\) from \(I_{i,j,a}(u_k)>0\).
The final refinement forces
\begin{equation}\label{eq:positive-forced}
                     \nu_i([a]\cap \dot K_{ij})>0
\end{equation}
for each listed test, with all labels unchanged.
\end{enumerate}

At step \(n\), insert the next coordinate of \(\delta\) and
add a successor to each previously protected node.
For \(i=n\), use \eqref{eq:mass} to choose \(j_i\) with
\(I_{i,j_i,\varnothing}(u_0)>0\). For \(i\leq n\), refine each
current cylinder into two disjoint cylinders of length at least
\(n+1\) with positive \(I_{i,j_i,\cdot}(u_0)\), by nonatomicity.
Force the new list by \eqref{eq:positive-forced}. The unions of
protected trees give a fusion \(q\): at each coordinate every
protected node acquires infinitely many protected successors.
The nested cylinders give \(Q_i\subseteq P_i\). Their diameters
tend to zero, so \eqref{eq:positive-forced} and closedness
give \(q\Vdash Q_i\subseteq\dot K_{i,j_i}\), including new branches.
\end{proof}

\subsection{Null sets and countable coordinate codes}

Use the closed space \(\mathcal Z\) of \emph{null hull codes}
\(z=(z_j)_{j\geq1}\in\prod_{j\geq1}\mathcal P(2^{<\omega})\) with
\[
 \mu\Bigl(\bigcup_{a\in z_j}[a]\Bigr)\leq2^{-j},\qquad
 U_n(z)=\bigcap_{j=1}^n\bigcup_{a\in z_j}[a],\qquad
 N(z)=\bigcap_{n\geq1}U_n(z).
\]
Membership in \(U_n(z)\) is open jointly in \(n,z\) and the point.
Every null set is contained in an \(N(z)\).

\begin{lemma}\label{lem:null-avoid}
In a countable Laver iteration, let \(p\Vdash\dot z\in\mathcal Z\).
For countable \(D_0\subseteq 2^\omega\) and nonempty perfect
\(P_i\subseteq 2^\omega\) in \(V\), there are \(q\leq p\),
nonempty perfect \(Q_i\subseteq P_i\) in \(V\), and names
\(\dot y,\dot m_i,\dot n_x\) with
\begin{equation}\label{eq:avoid-sm}
 q\Vdash (\dot y+Q_i)\cap U_{\dot m_i}(\dot z)=\varnothing
       \ (i\in\omega),\qquad
 q\Vdash \dot y+x\notin U_{\dot n_x}(\dot z)\ (x\in D_0).
\end{equation}
\end{lemma}
\begin{proof}
Take nonatomic probabilities \(\nu_i\) supported on \(P_i\).
In the extension, Fubini gives
\[
 \int_{2^\omega}\nu_i(\{a:y+a\in N(z)\})\,d\mu(y)=0 .
\]
Choose one \(y\) satisfying the resulting measure-one conditions
and avoiding \(x+N(z)\) for every \(x\in D_0\). Choose \(n_x\)
witnessing avoidance and \(m(i,j)\) with
\[
 K_{ij}=P_i\setminus(y+U_{m(i,j)}(z)),\qquad
 \nu_i(K_{ij})\geq 1-2^{-j}.
\]
Apply Lemma~\ref{lem:perfect} to these names and set
\(\dot m_i=\dot m(i,j_i)\).
\end{proof}

For the continuous reading theorem of \cite{schilhan}, Laver
fusion \(\leq_n\) keeps the stem and the first \(n\) levels.
On each cone at level \(n\), assign rank \(0\) to nodes whose
cones admit a pure extension in the open dense set. Infinitely
many lower-rank successors give a rank. Unranked nodes would form
a Laver tree contradicting density. Prune to a rank-zero
front and paste. Applying this to successive digits and fusing
gives Axiom~A with continuous reading of names.

By \cite[Lemmas 2.2--2.3]{schilhan}, any condition and real name
admit a refinement coded by countable \(J\), a closed
\(S\subseteq(\omega^\omega)^J\), and a continuous reading on \(S\).
Every nonempty relative basic open set admits a stronger
condition forcing membership there. Reindex by \(\delta=\ot(J)\).
The initial projections \(S_\beta=S\res\beta\) are closed and
\[
 S_{\beta+1}=\{(a,b):a\in S_\beta,\ b\in[T_\beta(a)]\},\qquad
 S_\lambda=\bigcap_{\beta<\lambda}
        \{a\in(\omega^\omega)^\lambda:a\res\beta\in S_\beta\}
 \quad(\lambda\text{ limit}).
\]
The \(T_\beta(a)\) are continuously given Laver trees. These
Borel identities are absolute and define a condition on
\(\delta\) or on \(J\), with unrestricted trees outside \(J\).

For a reading \(f:S\to\mathcal Z\), apply
Lemma~\ref{lem:null-avoid} on \(\delta\). Refine by continuous
reading once more to \(S'\subseteq S\) and continuous \(y,m_i,n_x\).
The inclusion and the requirements
\[
 (y(a)+Q_i)\cap U_{m_i(a)}(f(a))=\varnothing,\qquad
 y(a)+x\notin U_{n_x(a)}(f(a))
\]
are closed, so basic-open density gives them on all of \(S'\).
Borel absoluteness on \(S'\times Q_i\) and \(S'\) includes new
branches. Reinsert \(S'\) on \(J\). Its fiber trees are included
in the old ones, so it is a refinement forcing \eqref{eq:avoid-sm}
in the original iteration.

\subsection{The recursion under \texorpdfstring{\(\CH\)}{CH}}

\begin{proof}[Proof of Theorem~\ref{thm:dBC}]
For closed \(P\subseteq2^\omega\) and \(n\in\omega\), write
\(P\res n=\{x\res n:x\in P\}\) for the set of its length-\(n\) prefixes.
Enumerate the real-coded \((\delta,S,(T_\beta)_\beta,f)\), including
initial projections, in length \(\omega_1\). Maintain countable
perfect-set families starting with \(\mathcal P_0=\{2^\omega\}\).
For \(\eta<\xi\) require
\[
 \forall Q\in\mathcal P_\xi\ \exists P\in\mathcal P_\eta\ (Q\subseteq P),
 \qquad
 \forall P\in\mathcal P_\eta\ \forall n\ \exists Q\in\mathcal P_\xi\
 (Q\subseteq P\ \land\ Q\res n=P\res n).
\]
At step \(\xi\), apply Lemma~\ref{lem:null-avoid} and the code
refinement to the \(\xi\)-th code, the nonempty \(P\cap[a]\) from
\(\mathcal P_\xi\), and \(D_0=\{x_\eta:\eta<\xi\}\).
For the returned \(Q(P,a)\), take
\[
 \mathcal P_{\xi+1}
  =\left\{\bigcup_{a\in P\res n}Q(P,a):P\in\mathcal P_\xi,\ n\in\omega\right\},
 \qquad x_\xi\in\bigcup\mathcal P_{\xi+1}\setminus D_0 .
\]
At a limit \(\lambda\), for each earlier \(P,n\) choose a chain
\(P=P_0\supseteq P_1\supseteq\cdots\) at cofinal levels below
\(\lambda\). Keep \(P_{k+1}\res n_{k+1}=P_k\res n_{k+1}\), with
\(n_0=n\) and \(n_{k+1}\) large enough to split every retained
length-\(n_k\) cylinder. Use the intersections for \(\mathcal P_\lambda\).

Put \(X=\{x_\xi:\xi<\omega_1\}\). Given a null name, read its
hull code on countable coordinates below a refinement.
At its code's stage \(\xi\), \eqref{eq:avoid-sm} applies to
\[
 X\subseteq D_0\cup
       \bigcup\{Q(P,a):P\in\mathcal P_\xi,\ P\cap[a]\ne\varnothing\}.
\]
Reinsert the refinement to force \(\dot y\notin\check X+N(\dot z)\).
Density gives \(\check X\in\SM\) and properness preserves its size.
\end{proof}

\section{\texorpdfstring{\((\EE,\MM)^*\)}{(E, M)*}}

Weiss asked whether \((\EE,\MM)^*=[2^\omega]^{\leq\aleph_0}\) is
consistent. Tsaban asked whether \(\mathsf{ZFC}\) guarantees an
uncountable \(X\) with \(X+E\ne2^\omega\) for all \(E\in\EE\)
\cite[Questions 9--10]{weiss}. Cie\'slak showed that countability
of every \(X\) with this sum property is equivalent to the
countability statement in Weiss's question \cite[Theorem 2.17]{cieslak}. We build a forcing iteration in which
each uncountable \(X\) admits an \(E\in\EE\) with \(X+E=2^\omega\),
answering Weiss affirmatively and Tsaban negatively.

\begin{theorem}\label{thm:em}
There is a forcing extension of a model of \(\CH\) satisfying
\[
 \forall X\in[2^\omega]^{\aleph_1}\ \exists E\in\EE\quad X+E=2^\omega .
\]
In particular \((\EE,\MM)^*=[2^\omega]^{\leq\aleph_0}\) is consistent.
\end{theorem}

\subsection{The preservation relation}

Put
\[
 \begin{gathered}
 T(0)=2,\quad T(i+1)=2^{T(i)},\quad
 u(r)=\max(2,\min\{i:r\leq T(i)\}),\\
 Q_t=T(t),\quad |J_t|=Q_t,\quad q_n=Q_t\ (n\in J_t),\quad
 h_i(t)=T(u(t)^{i+1}),\quad Y=\prod_n q_n .
 \end{gathered}
\]
The \(J_t\), \(t\geq2\), partition \(\omega\) into successive intervals.
For fixed \(i\), \(h_i(t)=o(Q_t)\), and \(\sum_n q_n^{-1}=\infty\).

For \(i\in\omega\) and \(b\in\mathbb Q_{>0}\), define classes
\(\mathcal S_i\) of \emph{set-valued predictors} and \(\mathcal W_{i,b}\)
of \emph{weighted predictors}. Each predictor is a sequence \((f_n)_n\)
in one of these classes. For \(n\in J_t\),
\(\sigma\in\prod_{m<n}q_m\), and \(v<q_n\), require
\[
 \begin{array}{lll}
 \mathcal S_i: & f_n(\sigma)\subseteq q_n,&
 |f_n(\sigma)|\leq\min(h_i(t),q_n-1),\\
 \mathcal W_{i,b}: & f_n(\sigma,v)\in[0,1]\cap Q_t^{-2}\mathbb Z,&
 \displaystyle\sum_{v<q_n} f_n(\sigma,v)\leq h_i(t).
 \end{array}
\]
The two classes have the following respective \emph{success conditions}
at \(y\in Y\) on \(J_t\):
\[
 \forall n\in J_t\quad y(n)\notin f_n(y\res n)
 \qquad\text{or}\qquad
 \sum_{n\in J_t}f_n(y\res n,y(n))\leq h_i(t)t^b.
\]
Write \(fR_jy\) for success on all \(J_t\) with \(t\geq\max(2,j)\)
and \(R=\bigcup_jR_j\). Write \(f\res J_t=(f_n)_{n\in J_t}\).
Encode the class by the first coordinate and each \(f\res J_t\)
by one subsequent coordinate. The disjoint union of the classes
then has a closed code space and the \(R_j\) are closed and
arithmetic. For \(y\in\omega^\omega\) reduce \(y(n)\) modulo \(q_n\).

For a finite family and large \(t\), the set-valued predictors leave
at least \(Q_t/2\) choices at each \(n\in J_t\). Choose uniformly
among them given the preceding choices. For \(f\in\mathcal W_{i,b}\),
\[
 \mathbb E\sum_{n\in J_t} f_n(y\res n,y(n))\leq 2h_i(t),\qquad
 \Pr(f\text{ fails on }J_t)\leq 2t^{-b}.
\]
Thus every sufficiently late interval has a successful extension
of any prefix. Letting the finite family increase slowly gives
a common \(R\)-witness for each countable family. These are the
hypotheses of the preservation theorem \cite[Section 2]{gk}.

On \(J_t\), combine \(m_t=O(\log^2(t+2))\) restrictions from
\(\mathcal S_i\) by pointwise union in \(\mathcal S_{i+1}\).
For \(\mathcal W_{i,b}\), take half the pointwise average and round
up to \(Q_t^{-2}\mathbb Z\), using \(\mathcal W_{i,b/2}\).
For large \(t\), the bounds defining those classes hold and
\(2m_t h_i(t)t^{b/2}\leq h_i(t)t^b\). Thus success of the
combined predictor gives success of each constituent restriction
on sufficiently late intervals. Use empty sets or zero weights
on the remaining intervals.

\subsection{Finite distributions}

Let \(H\) be the \emph{direct sum} of countably many copies of
the two-element field \(\mathbb F_2\). For \(a\in 2^\omega\), its
\emph{support} is \(\supp(a)=\{n:a(n)\ne0\}\).
\[
 \begin{aligned}
 H&=\mathbb F_2^{(\omega)}=\bigoplus_{n<\omega}\mathbb F_2
   =\{a\in2^\omega:|\supp(a)|<\aleph_0\},\\
 H_l&=\{a\in H:\forall n\ge l\ a(n)=0\}\cong\mathbb F_2^l .
 \end{aligned}
\]
For \(a\in H\) and \(x\in 2^\omega\), the sum
\(a\cdot x=\sum_n a(n)x(n)\) has finitely many nonzero terms and
is taken in \(\mathbb F_2\). For a probability \(\rho\) on \(H_l\),
use the \emph{characters} \(\chi_x\) and the \emph{Fourier transform}
\(\widehat\rho\).
\[
 \chi_x(a)=(-1)^{a\cdot x},\quad
 \widehat\rho(x)=\sum_a\rho(a)\chi_x(a),\quad
 B_\rho(r)=\{x\in H_l:|\widehat\rho(x)|\geq1/r\},\quad c_\rho(r)=|B_\rho(r)|.
\]
A nondecreasing integer bound \(c\) is \emph{admissible} when
\(u(c(r))=o(u(r)^2)\). Finite sums and products preserve this
condition, as does substitution \(r\mapsto v(r)\) with
\(u(v(r))=u(r)+O(1)\). For admissible \(c_i\), diagonalization
gives \(b(r)\nearrow\infty\) with \(\sum_{i\leq b(r)}c_i(2r)\)
admissible.

Under \(\CH\) fix a selective free ultrafilter \(U\) on the
positive integers, with
\begin{equation}\label{eq:selective}
 \forall (L_i)_{i\geq1}\in U^\omega\
 \exists\{l_1<l_2<\cdots\}\in U\quad\forall i\geq1\ l_i\in L_i .
\end{equation}
For example, enumerate subsets and sequences in length \(\omega_1\).
In a descending \(\subseteq^*\)-chain take pseudointersections at
countable stages. For each sequence either thin into some
\(\omega\setminus L_i\) or take a diagonal set as in \eqref{eq:selective}.

Let \(\mathcal A\) consist of \(A\subseteq H\) for which
\[
 \exists L\in U\ \exists c\text{ admissible}\ \forall l\in L\
 \exists\mu_l\text{ a probability on }H_l\quad
 \supp\mu_l\subseteq A\cap H_l,\qquad c_{\mu_l}\leq c .
\]
This family is upward closed. For probabilities \(\rho,\mu\) on \(H_l\),
their relative entropy is
\[
 D(\rho\Vert\mu)=\sum_{a\in H_l:\,\rho(a)>0}
     \rho(a)\log\frac{\rho(a)}{\mu(a)},
\]
with value \(+\infty\) if \(\rho\) assigns positive mass to a point of zero
\(\mu\)-mass. For \(r\geq1\) and a finite bound \(D_*\geq D(\rho\Vert\mu)\), let
\(L(r,D_*)=\lceil e^{100r(D_*+1)}\rceil\). Then
\begin{equation}\label{eq:entropy}
 c_\rho(r)\leq L(r,D_*)\,c_\mu(L(r,D_*)).
\end{equation}
Indeed, restrict \(\rho\) to \(d\rho/d\mu\leq H_0=e^{4r(D_*+1)}\),
obtaining \(\lambda\). By \(s\log s\geq-1/e\),
\[
 (\rho-\lambda)(H_l)\leq (4r)^{-1},\qquad
 |\widehat\lambda|\geq(2r)^{-1}\text{ on }B_\rho(r),\qquad
 \int(d\lambda/d\mu)^2\,d\mu\leq H_0 .
\]
Take a maximal list of \(m\) points of \(B_\rho(r)\) with differences
outside \(B_\mu(L(r,D_*))\). Align signs and use Cauchy--Schwarz:
\[
 m^2/(4r^2)\leq H_0(m+m(m-1)/L(r,D_*)),\qquad
 m\leq8r^2H_0\leq L(r,D_*).
\]
The translates of \(B_\mu(L(r,D_*))\) at the list cover
\(B_\rho(r)\).

Two consequences will be used. For a partition of \(A\in\mathcal A\)
into two sets, condition on a side of mass at least \(1/2\) on a
set in \(U\). By \eqref{eq:entropy} that side belongs to \(\mathcal A\).
If \(A\cap A_j\in\mathcal A\) for every \(j\geq1\), choose a
single witness \((\mu_l)_l,c\) for \(A\) with
\(\lim_U\mu_l(A_j)>0\) for all \(j\). To do so, mix the witnesses
with positive weights, using a fixed witness for \(A\) where
a component is undefined. Take a slow \(b(r)\) as above and
weights with tail past \(b(r)\) at most \(1/(2r)\).
A mixture coefficient of size \(1/r\) comes from a coefficient
of size at least \(1/(2r)\) in one of the first \(b(r)\) components.

\subsection{Updating the distributions}

\begin{lemma}\label{lem:finite}
Fix an admissible \(c\) and a finite sequence of predictor classes,
one for each \(k<m\). For \(a\in H_l\) take \(f^{a,k}\) in the \(k\)-th
class. Given \(c_\mu\leq c\) and \(A\subseteq H_l\), there are auxiliary
predictors such that their success at \(y\) on every \(J_t\)
for \(t\geq b\) yields \(\rho\) with
\[
 \rho(A)=\mu(A),\qquad c_\rho\leq c',\qquad
 \supp\rho\subseteq\{a\in\supp\mu:\forall k<m\ f^{a,k}R_b y\}.
\]
The admissible bound \(c'\), the number and classes of auxiliary
predictors, and the lower bound on \(b\) depend only on \(c\) and
the original classes.
\end{lemma}

\begin{proof}
Let \(I_{\mathrm w}\subseteq m\) index the weighted classes
\(\mathcal W_{i_k,b_k}\), and put
\(\gamma=\min(\{1\}\cup\{b_k:k\in I_{\mathrm w}\})\).
Take \(d\geq2\) above the original width indices and set
\[
 H(t)=h_d(t),\qquad w(t)=2^{H(t)+t},\qquad
 \epsilon_t=e^{-H(t)t^\gamma/2}\leq 2^{-t}/(100w(t))\quad(t\geq b).
\]
Start at \(\mu\) with partition \(\{A,A^c\}\). At coordinate
\(n\in J_t\), refine the current partition by the characters
\(\chi_x\) with \(x\in B_{\rho_n}(w(t))\), where \(\rho_n\)
is the current distribution. Retain all refinements at subsequent
coordinates.

For the prefix \(\sigma=y\res n\), put \(a\) in \(B_v\) when
\(v\in f_n^{a,k}(\sigma)\) for some \(k\notin I_{\mathrm w}\),
or when \(g_a^k(v)=H(t) f_n^{a,k}(\sigma,v)/h_{i_k}(t)>1\)
for some \(k\in I_{\mathrm w}\). Thus each \(a\) lies in at most
\(mH(t)\) of the \(B_v\).
For a partition cell \(I_0\) of positive mass, put
\(p_{I_0}(v)=\rho_n(B_v\mid I_0)\). The auxiliary set-valued
predictor takes the value
\begin{equation}\label{eq:delete}
 \{v:\exists I_0\ p_{I_0}(v)>1/2\ \text{or}\ \rho_n(B_v)>1/(100w(t))\}.
\end{equation}
For \(v=y(n)\) outside this set, condition each cell on \(H_l\setminus B_v\)
while keeping its total mass. On the surviving points in each cell
the density relative to \(\mu\) remains constant. For the resulting \(\rho'\),
\begin{align}
 \|\rho'-\rho_n\|_1 &=2\rho_n(B_v)\leq1/(50w(t)),\notag\\
 D(\rho'\Vert\mu)-D(\rho_n\Vert\mu)
 &=\sum_{I_0}\rho_n(I_0)\log\frac1{1-p_{I_0}(v)}
       \leq2\rho_n(B_v).\label{eq:loss}
\end{align}

For an auxiliary weight function of \(v\) with bounded values and
sum \(O(H(t))\), divide by a sufficiently large fixed constant and
round up to \(Q_t^{-2}\mathbb Z\). Success in \(\mathcal W_{d,\gamma/4}\)
then bounds the unscaled sum over \(J_t\) by \(O(H(t)t^{\gamma/4})\).
Use this for \(v\mapsto\rho_n(B_v)\).

For \(k\in I_{\mathrm w}\) and \(I\in\{A,A^c\}\) of positive mass, put
\[
 \begin{aligned}
 L_n(a)&=\sum_{\substack{m\in J_t\\m<n}}f_m^{a,k}(y\res m,y(m)),
 &\lambda_k&=H(t)/h_{i_k}(t),\\
 Z_n&=\mathbb E_{\rho_n(\cdot\mid I)}e^{\lambda_k L_n},
 &\tau_n(a)&=\rho_n(a\mid I)e^{\lambda_k L_n(a)}/Z_n .
 \end{aligned}
\]
Writing \(I(a)\) for the cell of \(a\), the coordinate update gives
the following bound before conditioning at the end of the interval
\[
 \frac{Z_{n+1}}{Z_n}
 =\sum_{a\notin B_v}\frac{\tau_n(a)e^{g_a^k(v)}}{1-p_{I(a)}(v)}
 \leq 1+6\left(\sum_a\tau_n(a)g_a^k(v)1_{\{g_a^k(v)\leq1\}}
                   +\sum_{I_0}\tau_n(I_0)p_{I_0}(v)\right).
\]
The parenthesis defines another auxiliary weight function of \(v\).
Its values are at most \(2\) and their sum is at most \((m+1)H(t)\).
Since \(Z=1\) initially on \(J_t\), success gives
\(\log Z=O(H(t)t^{\gamma/4})\) at its end.
Exponential Markov bounds the failing mass on each \(I\) by
\[
 \sum_{k\in I_{\mathrm w}} e^{O(H(t)t^{\gamma/4})-H(t)t^{b_k}}
 \leq\epsilon_t .
\]
Condition on satisfying every weight inequality within each \(I\),
keeping its total mass. The change in \(\ell^1\) is at most
\(2\epsilon_t\). If \(D_0\) is the relative entropy immediately before
this conditioning, the new relative entropy is at most
\(D_0/(1-\epsilon_t)+2\epsilon_t\), by nonnegativity of the log density
on the remaining points. Together with \eqref{eq:loss} this gives,
for some constant \(C_1\),
\[
 D(\rho_n\Vert\mu)\leq C_1\left(1+\sum_{s=b}^t H(s)s^{\gamma/4}\right)
                  \leq w(t)\quad(n\in J_t),
\]
also after the update at the end of \(J_t\).
For arbitrary prefixes, give the auxiliary predictors empty sets
or zero weights after the first forbidden value or the first excess
over the cumulative loss bound or the bound \(\epsilon_t\).
Along a successful \(y\) no first violation can occur, by the
nonnegative loss sums and the preceding estimates.

The set of frequencies used for refinements on \(J_t\) up to \(n\) is
\[
 \Gamma_{t,n}=\bigcup_{\substack{m\in J_t\\m\leq n}}B_{\rho_m}(w(t)).
\]
Once a frequency is used, its coefficient stays fixed until the
end of the interval, because the partition cell masses are fixed.
Thus \(\Gamma_{t,n}\subseteq B_{\rho_n}(w(t))\). By \eqref{eq:entropy},
\[
 \begin{gathered}
 |\Gamma_{t,n}|\leq B(t):=L(w(t),w(t))c(L(w(t),w(t))),\\
 \#\text{positive cells}\leq 2^{1+tB(t)},\qquad
 |\text{set in \eqref{eq:delete}}|\leq mH(t)(2^{2+tB(t)}+100w(t)).
 \end{gathered}
\]
The last bound uses \(\sum_v p_{I_0}(v)\leq mH(t)\) and
\(\sum_v\rho_n(B_v)\leq mH(t)\). Since \(u(w(t))=O(u(t)^{d+1})\)
and \(u(B(t))=O(u(t)^{2d+2})\),
\[
 u\bigl(mH(t)(2^{2+tB(t)}+100w(t))\bigr)=O(u(t)^{2d+2}).
\]
Thus a fixed class \(\mathcal S_i\) suffices for all large \(t\).

Mass at a point increases until deletion, so the distributions
converge on \(H_l\). For \(r\geq1\), let \(t_0\geq b\) be the first
\(t\) with \(w(t)\geq10r\), and let \(\rho_*\) be the distribution
at its start. Then \(D(\rho_*\Vert\mu)\leq10r\).
Suppose \(|\widehat\rho_*(x)|<1/(2r)\). At the first
\(n\in J_t\), \(t\geq t_0\), with \(x\in B_{\rho_n}(w(t))\),
the coefficient has size at most
\[
 \frac1{2r}+\frac1{50w(t_0)}+2\sum_{s\geq t_0}\epsilon_s
\]
by the preceding threshold and \eqref{eq:loss}, including the
possible update at an interval end. From this \(n\) on,
conditioning within cells preserves the coefficient. Updates at
interval ends add at most \(2\sum_{s\geq t_0}\epsilon_s\) to the bound.
If \(x\) never reaches a threshold, its coefficient tends to zero.
Thus \(B_\rho(r)\subseteq B_{\rho_*}(2r)\) and
\[
 c_\rho(r)\leq L(2r,10r)c(L(2r,10r)).
\]
The bound is admissible. Conditioning enforces the support
requirement and preserves \(\rho(A)=\mu(A)\).
\end{proof}

\subsection{From finite agreement to preservation}

A point \(y\in Y\) \emph{covers} \(M\) when \(fRy\) for every
predictor \(f\in M\).

\begin{lemma}\label{lem:ultralimit}
Let \(M\prec H(\theta)\) be countable and contain the parameters
above. In \(M\) take \(A\subseteq H\) and sequences
\((f^{a,k})_{a\in H,k<m},(f^{*,k})_{k<m}\), with \(f^{a,k}\)
and \(f^{*,k}\) in the same class for every \(a,k\). Put
\[
 A_b=\{a:\forall k<m\ \forall t\in[2,b)\
                             f^{a,k}\res J_t=f^{*,k}\res J_t\}.
\]
Suppose \(y\) covers \(M\), \(A\cap A_b\in\mathcal A\) for all \(b\),
and \(f^{*,k}R_{j_k}y\) for all \(k<m\). Then
\(A\cap\{a:\forall k<m\ f^{a,k}R_{j_k}y\}\in\mathcal A\).
\end{lemma}
\begin{proof}
In \(M\), mix witnesses to get \((\mu_l)_l,c\) for \(A\) on
\(L\in U\) with \(\lim_U\mu_l(A_b)>0\) for each \(b\).
In \(M\) choose \(j_0\in\omega\) so that \(b_j=2^{j+j_0}\) meets the
uniform lower bound of Lemma~\ref{lem:finite} for each \(j\geq1\).
For \(l\in L\) and \(j\geq1\), let \(P^{l,j}\) be the
auxiliary tuple of Lemma~\ref{lem:finite} for \(\mu_l,A_{b_j}\cap H_l\).
Take the \(U\)-limit on each interval, which is a finite coordinate:
\[
 P^{*,j}\res J_t=\lim_{l\to U}P^{l,j}\res J_t .
\]
Use \eqref{eq:selective} to get \(\{l_1<l_2<\cdots\}\in U\)
with \(l_i\in L\) and, for \(j\leq i\),
\[
 P^{l_i,j}\res J_t=P^{*,j}\res J_t\quad(2\leq t\leq b_i),\qquad
 \mu_{l_i}(A_{b_j})\geq\tfrac12\lim_U\mu_l(A_{b_j}).
\]
On \(J_t\) combine, componentwise,
\[
 P^{*,j}\res J_t\ (b_j\leq t),\qquad
 P^{l_i,j}\res J_t\ (j\leq i,\ b_i<t).
\]
There are \(O(\log^2(t+2))\) restrictions per component and all
choices are in \(M\). Hence eventually all restrictions succeed
at \(y\). Choose \(b_j\) beyond that point. For \(i\geq j\),
\(P^{l_i,j}\) succeeds at every \(t\geq b_j\), by agreement with
the limit for \(t\leq b_i\) and by inclusion among the combined
restrictions for \(t>b_i\).
Apply Lemma~\ref{lem:finite}, then condition on \(A_{b_j}\)
using \eqref{eq:entropy} and its positive lower mass bound.
For \(t<b_j\) use the agreement on \(A_{b_j}\).
These distributions on \(\{l_i:i\geq j\}\in U\) are the witness.
\end{proof}

\subsection{The iterand}

\(\mathbb S\) consists of sequences \((\mathcal B_s^p)_s\) of
countable families in \(\mathcal P(H)\), for \(s\in H^{<\omega}\), with
\[
 \bigcap\mathcal F\in\mathcal A
       \quad(\mathcal F\in[\mathcal B_s^p]^{<\omega}),\qquad
 \{a\in H\setminus\{0\}:a\res k=0\}\in\mathcal B_s^p\quad(k\in\omega).
\]
Set \(q\leq p\) iff \(\forall s\ \mathcal B_s^p\subseteq\mathcal B_s^q\).
Uniform measures on \(\{a\in H_l\setminus\{0\}:a\res k=0\}\)
witness \(c_\mu(r)\leq2^k(r+1)\) for the initial families.
Unions give \(\sigma\)-closure.

If \(B\subseteq H\) cannot be added at \(s\), take a finite intersection
\(A\) with \(A\cap B\notin\mathcal A\). For each finite intersection
\(A'\), partition \(A\cap A'\) to get \((A\cap A')\setminus B\in\mathcal A\).
Thus one can add \(H\setminus B\). The generic families generate
free ultrafilters \(D_s\), since \(\mathbb S\) adds no reals. Write
\(\bar D=(D_s)_{s\in H^{<\omega}}\).

Fix uncountable \(X\subseteq2^\omega\) and \(y\in Y\) in the
ground model. Let \(\widetilde y\) concatenate the \(\log_2q_n\)
bits of \(y(n)\). Below any \(p\in\mathbb S\) choose \(q\leq p\)
and \(x\in X\) with
\begin{equation}\label{eq:character}
 \{a\in H:a\cdot x=\widetilde y(|s|)\}\in\mathcal B_s^q
                  \qquad(s\in H^{<\omega}).
\end{equation}
Choose a witness \((\mu_l)_l,c\) for each finite intersection.
Distinct points eventually have distinct prefixes, so
\[
 \bigl|\{x\in 2^\omega:\lim_U|\widehat\mu_l(x\res l)|>1/r\}\bigr|
 \leq c(r).
\]
Avoid these exceptions for all \(r\) and witnesses. Then every
set in \eqref{eq:character} has \(U\)-limit mass \(1/2\) for
each witness. Condition using \eqref{eq:entropy}.

In the \(\mathbb S*\dot{\mathbb L}_{\bar D}\)-extension, write
\((a_j)_{j\in\omega}\) for the ultralaver generic branch. It satisfies
\[
 \begin{gathered}
 \forall^\infty j\quad
 a_j\ne0,\qquad
 \supp(a_j)\cap\bigcup_{i<j}\supp(a_i)=\varnothing,\\
 \exists x\in X\ \forall^\infty j\quad a_j\cdot x=\widetilde y(j)
                       \qquad(X,y\text{ as above}).
 \end{gathered}
\]
Use the initial families for the first line and \eqref{eq:character}
for the second.

A \emph{pure decision} is a decision by a pure extension. Its
value is unique at each stem. For a finite-valued name, a node
without a pure decision has a set in \(D_s\) of successors
without one, by amalgamation of decisions of a common value.
Restricting to these successors would contradict density of decisions.

For \(\dot f\) of a specified class, write \(g_s\res J_t\) for the
pure decision at \(s\) of \(\dot f\res J_t\). Deciding the tuple for
\(t<b\) gives
\begin{equation}\label{eq:agreement}
 \{a:\forall t\in[2,b)\quad g_{s^\frown a}\res J_t=g_s\res J_t\}\in D_s
 \qquad(b\in\omega).
\end{equation}

\begin{lemma}\label{lem:case-a}
The forcing \(\mathbb S*\dot{\mathbb L}_{\bar D}\) is proper
and densely preserving for \((R_j)_j\)
\cite[Definition 2.1]{gk}.
\end{lemma}
\begin{proof}
\(\sigma\)-closure and the ccc give properness. Use the dense
pairs \((p,T)\) with actual trees. For countable \(M\prec H(\theta)\)
and \(y\) covering \(M\), take a starting condition and names
\(\dot f^k\) with \emph{interpretations} \(f^{*,k}\) in \(M\).
Take descending witnesses \((p_l,T_l)_l\in M\) below that condition with
\[
 (p_l,T_l)\Vdash\forall k<m\quad \dot f^k\res l=f^{*,k}\res l
 \qquad\text{as codes}.
\]
Replace names off their interpreted classes by empty sets or zero
weights, keeping agreement below \((p_l,T_l)\) for \(l\geq1\).
In \(M\) take a lower bound of the \(p_l\) deciding \((g^k_s)_s\).
Same-stem compatibility gives
\[
 s_l=\stem(T_l),\qquad g^k_{s_l}\res l=f^{*,k}\res l\qquad(l\geq1).
\]
In \(M\), combine \(g^k_{s_l}\res J_t\) for \(l=2^{r+2}\leq t+2\).
Every constituent succeeds at \(y\) for \(t\geq t_*\), for some \(t_*\).
Choose \(l=2^{r+2}>t_*+2\). Then
\[
 \begin{array}{ll}
 g^k_{s_l}\res J_t=f^{*,k}\res J_t & (t+2<l),\\
 g^k_{s_l}\text{ succeeds on }J_t & (l\leq t+2).
 \end{array}
\]
Hence \(g^k_{s_l}R_jy\) whenever \(f^{*,k}R_jy\). Start at \(T_l\),
or the original tree when \(m=0\).

Below the chosen bound, take the union \(p_\infty\) of a descending
sequence in \(\mathbb S\cap M\) meeting the dense sets in \(M\).
It decides \((g_s)_s\) for each name in \(M\) of a specified class.
Add at each \(s\)
\[
 B(s,g)=\{a:g_{s^\frown a}R_{j(s,g)}y\},\qquad
 j(s,g)=\min\{j:g_sR_jy\}.
\]
Each finite intersection \(A\) from \(\mathcal B_s^{p_\infty}\) is
in \(M\), since the families in the sequence are countable.
For finitely many added sets, take \(A_b\) from
Lemma~\ref{lem:ultralimit}. By \eqref{eq:agreement},
\[
 p_\infty\Vdash A_b\in D_s,\qquad A\cap A_b\in\mathcal A
 \qquad(b\in\omega).
\]
Here finite intersections generate \(D_s\). Lemma~\ref{lem:ultralimit}
gives \(A\cap\bigcap_g B(s,g)\in\mathcal A\), so the enlargement
\(p^+\) is a condition.

At depth \(r\), restrict successors by \(B(s,g)\) for the first
\(r\) sequences and all interpretation sequences. Once \(g\) is
included at \(s\), \(g_tR_{j(s,g)}y\) for every extending node \(t\).
A stronger stem deciding a failure of \(\dot f R_{j(s,g)}y\)
would contradict its pure value on the failing interval.
Thus the restriction preserves covering and the interpretation
relations. For arbitrary names, decide the class. The first-stage
master condition and second-stage ccc give \(M\)-genericity.
Refine to an actual pair.
\end{proof}

\subsection{The iteration and the covering set}

\begin{proof}[Proof of Theorem~\ref{thm:em}]
Iterate \(\mathbb S*\dot{\mathbb L}_{\bar D}\) for \(\omega_2\)
stages. The dense presentation is real-coded, so at each
intermediate stage \(\CH\) holds and supplies \(U\).
By Lemma~\ref{lem:case-a} and the preservation theorem
\cite[Theorem 2.4]{gk}, for every tail from \(V_\alpha\),
\begin{equation}\label{eq:tail-r}
 \forall f\text{ a predictor in the final model}\quad
          \exists y\in Y\cap V_\alpha\quad fRy .
\end{equation}
Indeed take a countable model in \(V_\alpha\) containing the
name and condition, choose \(y\) covering it, and use the
covering-preserving master condition.

Fix \(X\in[2^\omega]^{\aleph_1}\) in the final model and
\(\alpha<\omega_2\) with \(X\in V_\alpha\). For the branch
\((a_j)_j\) at stage \(\alpha\), group the bits \(a_j\cdot z\)
into blocks \(\pi_n(z)\in q_n\) of length \(\log_2 q_n\).
Take
\[
 E=\{w\in2^\omega:\forall^\infty n\ \pi_n(w)\ne0\}.
\]
This is \(F_\sigma\). Eventually the blocks are independent
uniform under Haar measure, by disjoint nonempty supports.
Thus \(\sum_n1/q_n=\infty\) gives \(\mu(E)=0\).
For any \(z\), apply \eqref{eq:tail-r} to the predictor in
\(\mathcal S_0\) given by \(f_n(\sigma)=\{\pi_n(z)\}\), and apply \eqref{eq:character} to the
resulting \(y\). Some \(x\in X\) satisfies
\[
 \pi_n(x)=y(n)\ne\pi_n(z)\quad\text{eventually},\qquad z-x\in E.
\]
Hence \(X+E=2^\omega\). Countable sets are in \((\EE,\MM)^*\)
because closed null sets are nowhere dense. Every uncountable
set contains a subset of size \(\aleph_1\), so the covering
assertion excludes it.
\end{proof}

\section*{Declaration of generative AI}
During the preparation of this work, the author used OpenAI Codex with
the \texttt{gpt-6.2-sol} and \texttt{gpt-6.3-astra} models to assist with
literature searches, the discovery and development of proofs, language
editing, and \LaTeX{} drafting.

\end{document}